%% file: main.tex
\documentclass[11pt,reqno]{amsart}
\input{preamble}
\title[Sharp stability for spectral recovery]{Sharp stability for spectral recovery\\ in multiquadratic fields}
\author{Chunqing Liu}
\author{Chuyu Liu}
\date{}
\thanks{\copyright\ 2026 Chunqing Liu and Chuyu Liu. Licensed under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\begin{document}
\begin{abstract}
For the \(4^r\) characters of a multiquadratic field we weight the critical-line zeros of their \(L\)-functions by the squared modulus of the Fourier transform of one unknown nonnegative test function. We recover the total weight by linear combinations of normalized subgroup averages. Among fields and support windows for which depth \(r+1\) is necessary, we determine the least worst-case amplification \(B_r\) of bounded observation errors. For all sufficiently large \(r\), it equals a minimum coefficient norm in \(r+1\) real variables and is attained on a single finite prime table. We prove \(B_r\asymp(3\sqrt3/2)^r\), compared with \(2\cdot3^r-1\) for unrestricted weights. Quadratic reciprocity forces the ramified contributions into stars and reduces the lower bound to two parity constraints. The corresponding polynomial problems have the same exponential rate but differ by a factor of order \(\sqrt r\). We identify a complementary error function law for the highest query layers and give its first correction. The arithmetic reduction uses the one-sided prime estimates of Alp\"oge and Claude.
\end{abstract}
\maketitle
\input{introduction}
\input{layers}
\input{arithmetic}
\input{rigidity}
\input{analysis}

\input{attainment}
\input{examples}
\section*{Acknowledgments}
The authors used ChatGPT to assist with this research.
\clearpage

\input{refs}
\end{document}

%% file: preamble.tex
\usepackage[letterpaper,textwidth=6.04in,textheight=8.88in,headheight=14pt,headsep=19pt,centering]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[unicode,hidelinks,pdfencoding=auto,bookmarksnumbered]{hyperref}
\hypersetup{pdfauthor={Chunqing Liu and Chuyu Liu},pdftitle={Sharp stability for spectral recovery in multiquadratic fields}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newcommand{\SpanR}{\operatorname{span}_{\mathbb R}}
\newcommand{\ec}{\operatorname{erfc}}

%% file: introduction.tex
\section{Introduction}\label{sec:intro}

How much can a common source reduce the cost of recovering a sum? Suppose that the unknowns are energies of \(4^r\) different \(L\)-functions and that a measurement retains only the characters trivial on a prescribed subgroup. If the energies vary freely, the first usable depth in the system below is \(r+1\), and the optimal error amplification is \(2\cdot3^r-1\). Now require that the entire list of energies be generated by a single short pulse. We allow its shape to vary arbitrarily, but keep its support window fixed. We also require that recovery at depth \(r\) remain impossible. Under these two restrictions the best exponential base drops from \(3\) to \(3\sqrt3/2\).

\subsection{The model}
Fix \(r\ge1\), and put \(n=2r+1\), \(d=r+1\). A prime table \(p=(p_1,\ldots,p_{2r})\) consists of distinct primes \(p_i\equiv1\pmod8\). The field
\[
 \mathbb Q(\sqrt {p_1},\ldots,\sqrt {p_{2r}})
\]
has Galois group \(G=\mathbb F_2^{2r}\), since valuations at the \(p_i\) detect the independent square classes. We call \(r\) the rank parameter, so \(G\) has binary rank \(2r\). Index its characters by \(c\subseteq[2r]=\{1,\ldots,2r\}\). The conductor is \(D_c=\prod_{i\in c}p_i\), and the corresponding primitive character is \(\chi_{D_c}(a)=(a/D_c)\). We take \(D_\varnothing=1\) and \(L(s,\chi_1)=\zeta(s)\).

For \(T>0\), an admissible profile \(k\) is a real, nonnegative \(C^\infty\) function supported in an interval of length strictly less than \(T\). Write
\begin{equation}\label{eq:energy}
 \widehat k(u)=\int_{\mathbb R} k(t)e^{iut}\,dt,\qquad
 Q_c(k)=\frac12\sum_{\gamma\in\mathbb R}
  \operatorname{ord}_{1/2+i\gamma}L(s,\chi_{D_c})\,|\widehat k(\gamma)|^2 .
\end{equation}
The sum is over zeros on the critical line, with their analytic multiplicities. Its convergence is recalled in Section~\ref{sec:span}. All characters use the \emph{same} \(k\).

Give the standard basis directions of \(G\) the labels \(1,\ldots,2r\), and their sum the label \(v\). Put \(I=[2r]\cup\{v\}\). The sum of the directions in \(S\subseteq I\) has character value
\[
 X_S(c)=(-1)^{|S\cap c|+|c|\mathbf1_{v\in S}} .
\]
Precisely \(S\) and \(S^c=I\setminus S\) give the same group element. Write \(\rho(S)\) for the shorter representative, and set
\begin{equation}\label{eq:model-span}
 \begin{gathered}
 \mathcal X=\{S\subseteq I:|S|\le r\},\qquad
 (\mathcal Fw)(S)=\sum_c w_c X_S(c),\\
 V_{p,T}=\SpanR\{Q(k):k\text{ admissible}\},\qquad R_{p,T}=\mathcal F V_{p,T}.
 \end{gathered}
\end{equation}
A table on \(\mathcal X\) is extended by \(f(S)=f(\rho(S))\). Our unknown is \(f=\mathcal FQ(k)\). For a nonempty set \(J\subseteq I\) one observes
\begin{equation}\label{eq:read}
 y_J(f)=2^{-|J|}\sum_{S\subseteq J} f(S)
 =\sum_{\substack{c:\ X_{\{i\}}(c)=1\\\text{for all }i\in J}}Q_c(k).
\end{equation}
The second identity follows by factoring the character average. Our target is \(f(\varnothing)=\sum_c Q_c(k)\). The empty query is excluded.

A formula at depth \(h\) is a choice of real numbers \(b_J\), independent of \(k\), such that
\begin{equation}\label{eq:formula}
 f(\varnothing)=\sum_{1\le |J|\le h} b_J y_J(f)
 \qquad(f\in R_{p,T}).
\end{equation}
Linearity makes this equivalent to exactness on every admissible profile. Only the proof may take linear combinations of profiles' energy vectors. Each distinct observation has one net coefficient. Thus \(M=\sum_J|b_J|\) is the exact worst error for independently chosen additive errors in \([-1,1]\). Write \(\kappa_h\) for the least such \(M\), with value \(+\infty\) if there is no formula, and \(\delta\) for the first feasible depth. Both notions also apply to any subspace of folded tables. Call \((p,T)\) \emph{admissible at depth \(d\)} if \(\delta(R_{p,T})=d\). We study
\begin{equation}\label{eq:Br}
 B_r=\inf_{\substack{p,\ T>0\\\delta(R_{p,T})=r+1}}
          \kappa_{r+1}(R_{p,T}).
\end{equation}

\subsection{Main results}
For a real polynomial \(P(z)=\sum_{s=1}^{d}c_s z^s\), write \(\|P\|_1=\sum_s|c_s|\) and \(p(w)=P((1+w)/2)-1\). The argument \(w\) distinguishes this polynomial from the prime table \(p\). Set \(C=3\sqrt3/2\).

\begin{theorem}\label{thm:main}
For all sufficiently large \(r\),
\begin{equation}\label{eq:main}
 B_r=\min\left\{\|P\|_1:
 \begin{array}{l}
 \deg P\le d,\quad P(0)=0,\quad P(1)=P(1/2)=1,\\
 p(w)+(-1)^d p(-w)=(-1)^r w^d
 \end{array}\right\}.
\end{equation}
A single finite prime table and a single window attain this value. Moreover
\[
 B_r\asymp C^r,\qquad \lim_{r\to\infty}B_r^{1/r}=\frac{3\sqrt3}{2}.
\]
One can take \(T=r\log4+\log r+O(1)\) and \(\max_i\log p_i\le\exp(O(r^2))\).
\end{theorem}

The depth condition has a single witness, the alternating table \(a(S)=(-1)^{|S|}\) on \(\mathcal X\). Another table tests the entire layer of queries of size \(r\). Put
\[
 D_r(S)=(-1)^{|S|}\bigl(2^{r-1}(r+2)-2^r\mathbf1_{|S|=r}\bigr)
 \quad(S\in\mathcal X).
\]
Let \(B_r^{[1]}\) impose the additional condition \(D_r\in R_{p,T}\) in \eqref{eq:Br}.

\begin{theorem}\label{thm:price}
We have \(B_r^{[1]}\asymp\sqrt r\,C^r\). On any sequence of admissible windows, take any exact depth-\(d\) formulas with \(M=O(C^r)\). Put \(c_s=\sum_{|J|=s}b_J\), \(W_s=2^{s-1}(\binom rs+\binom ds)\). For each fixed \(K>0\), uniformly for integers \(0\le k\le K\sqrt r\), with \(s=r-k,\ t=k/\sqrt r\),
\begin{equation}\label{eq:front-law}
 \frac{(-1)^{s-1}c_s}{W_s}=
 \ec\!\left(\frac{\sqrt5\,t}{2}\right)
 -\frac{H_1(t)}{\sqrt r}+O_K(r^{-1}),
\end{equation}
where \(H_1(t)=t\ec(\sqrt5\,t/2)+(1+5t^2/4)\sqrt{5/\pi}\,e^{-5t^2/4}\). The implicit constant may also depend on the bound for \(M/C^r\).
\end{theorem}

At \(k=0\) the limiting ratio is \(1\). Exactness on \(D_r\) would require equality to \(1\) at finite \(r\). The correction in \eqref{eq:front-law} rules this out for every formula of cost \(O(C^r)\). The larger quantitative obstruction in Theorem~\ref{thm:price} will follow from a uniform estimate for the deficit.

\subsection{Where the constant comes from}
The same depth can coexist with the full cost \(2\cdot3^r-1\) even if the table space has codimension one. Indeed, for two different points of one layer, imposing equality of their values preserves every radial table. This includes the extremizer for the full cost. We realize such examples arithmetically in both parity classes below. Consequently an upper bound obtained by choosing a window cannot be asserted for each window of its class.

We first determine the exact span of the common-profile energies. Besides the common terms and a conductor column, it has a generator at each visible prime power. An unramified prime marks one point. A ramified prime can couple two points. By quadratic reciprocity these edges form stars. In each star the vertices other than the chosen center lie in a single layer. This constrains the sums of the residual coefficients layer by layer, even if the window has no permutation symmetry.

Two parity problems survive at costs exponentially smaller than \(3^r\). The change of variables \(w=2z-1\) maps the unit disk to the disk of radius \(2\) about \(-1\). Applying \(w\,d/dw-s\) removes a prescribed monomial and extends control by parity to the reflected disk. Their union has logarithmic capacity \(C\). To recover the correct powers of \(r\) in the coefficient norm we extract two Fourier coefficients using weights that vanish at a degenerate stationary point. For odd \(r\) a further obstacle remains. One column of logarithms must be annihilated without changing the norm. Oscillation forced by a corner of the two disks supplies two sign-compatible allocations with opposite errors on that column.

\subsection{Context and dependence on arithmetic}
The finite observation model is related to the odd-relation threshold in \cite{P1}. We recall the full-space argument, since its two equality cases play distinct roles here. The norm duality belongs to classical optimal recovery \cite{Donoho}. Complex approximation also appears in population recovery \cite{PSW}, where the data are random and bias is allowed. Here the formula must be exact and the available subspace is itself determined by the arithmetic.

The distinction between a signed zero sum in an explicit formula and a nonnegative spectral energy matters here, as in \cite{SAC,Artin}. Section~\ref{sec:prime} states the external one-sided prime estimates of Alp\"oge and Claude in the form used in \cite{Sernau}, and derives the required zero-location statement. This is the deep arithmetic input to Theorem~\ref{thm:span}. For the provenance of the fixed version see also \cite{Sutherland}. The finite lower bounds, the polynomial estimates and the allocation argument can all be read independently of that input.

%% file: layers.tex
\section{Two equality cases and the intervening layers}\label{sec:finite}

In this section \(\mathcal R\) is any real subspace of tables on \(\mathcal X\). We use the convention \(y_\varnothing(f)=f(\varnothing)\) in identities only. Boolean inversion gives
\begin{equation}\label{eq:invert}
 f(S)=\sum_{J\subseteq S}(-1)^{|S|-|J|}2^{|J|}y_J(f).
\end{equation}
For \(1\le s\le d\) define a table on the short representatives by
\begin{equation}\label{eq:witness}
 W_s=2^{s-1}\left(\binom rs+\binom ds\right),\qquad
 D_s(S)=(-1)^{|S|}\left(W_s-2^s\binom{|S|}s\right).
\end{equation}
A numerical subscript on \(D\) here indexes a table, whereas a subset subscript in \eqref{eq:energy} indexes a conductor. A binomial coefficient is zero when its lower index exceeds its upper index.

\begin{proposition}\label{prop:free}
Every \(\mathcal R\) admits a formula at depth \(d\). More precisely,
\begin{align}
 \delta(\mathcal R)=d &\quad\Longleftrightarrow\quad a\in\mathcal R,
 \label{eq:depth}\\
 \kappa_d(\mathcal R)=2\cdot3^r-1 &\quad\Longleftrightarrow\quad f_*\in\mathcal R,
 \qquad f_*(S)=(-1)^{|S|}(2\cdot3^r-3^{|S|})\quad(S\in\mathcal X).
 \label{eq:fullcost}
\end{align}
For each layer we have
\begin{equation}\label{eq:single}
 D_s(\varnothing)=W_s,\qquad
 (-1)^{|J|-1}y_J(D_s)=\mathbf1_{|J|=s}\qquad(1\le |J|\le d).
\end{equation}
\end{proposition}

\begin{proof}
For \(|H|=d\) equate \eqref{eq:invert} on \(H\) and \(H^c\), whose sizes have opposite parity. Isolate the two empty terms and average over \(H\). Writing \(\bar y_s\) for the average over \(s\)-element queries gives
\begin{equation}\label{eq:freeformula}
 f(\varnothing)=\sum_{s=1}^d(-1)^{s-1}W_s\bar y_s(f),
 \qquad \sum_{s=1}^d W_s=2\cdot3^r-1.
\end{equation}
Indeed, the mean numbers of \(s\)-subsets on the two sides are \(\binom ds\) and \(\binom rs\). If all nonempty readings through depth \(r\) vanish, inversion forces \(f=f(\varnothing)a\). Conversely \(a\) has these vanishing readings. A target factors linearly through finitely many readings precisely when it vanishes on their common kernel. This proves \eqref{eq:depth}.

Substitution of the proposed readings in \eqref{eq:invert} gives \eqref{eq:witness} up to size \(d\), since there are \(\binom{|S|}s\) contributing subsets. The values at \(d\) and \(r\) agree by the definition of \(W_s\), proving \eqref{eq:single} after folding. Thus \(D_d=2^r a\) and \(\sum_sD_s=f_*\).

The observation map through depth \(d\) is injective by \eqref{eq:freeformula} and inversion. The norm of the target on its image, equipped with the sup norm, is
\begin{equation}\label{eq:dual}
 \kappa_d(\mathcal R)=
 \max\{ f(\varnothing): f\in\mathcal R,\ |y_J(f)|\le1\ (1\le|J|\le d)\}.
\end{equation}
In fact a norm-preserving extension to all observation vectors gives a coefficient vector of that same \(\ell^1\) norm. Compactness gives the maximum. Equality in \eqref{eq:freeformula} at the upper bound forces every signed reading to be \(1\), since each has strictly positive weight. The unique such table is \(f_*\). This proves \eqref{eq:fullcost}.
\end{proof}

The witnesses in \eqref{eq:dual} may be signed linear combinations of genuine energies. They need not themselves come from a nonnegative profile. This distinction is essential even for the depth witness.

\subsection{A threshold in the character variable}
Let \(2j(c)\) be the number of negative signs among the \(n\) values \(X_{\{i\}}(c)\). Their product is one. Put \(\alpha=\mathcal F^{-1}a\). For \(0\le m\le r\) let \(\mathcal U_m\) consist of the vectors \((\alpha_c H(j(c)))_c\) with \(H\) a real polynomial of degree at most \(m\).

\begin{proposition}\label{prop:band}
We have
\[
 \mathcal F\mathcal U_m=\operatorname{span}\{D_s:r-m<s\le d\},
 \qquad
 \kappa_d(\mathcal F\mathcal U_m)=\sum_{s>r-m}W_s.
\]
Consequently \(D_r\in\mathcal R\) for a space with \(\delta(\mathcal R)=d\) exactly when it contains \(\mathcal F\mathcal U_1\). If \(m/r\to\lambda\), the \(r\)-th root of the displayed cost tends to
\[
 \begin{cases}
 \exp\{\mathfrak h(\lambda)+(1-\lambda)\log2\},&0\le\lambda<1/3,\\
 3,&1/3\le\lambda\le1,
 \end{cases}
 \quad
 \mathfrak h(t)=-t\log t-(1-t)\log(1-t),
\]
with continuous endpoint values.
\end{proposition}

\begin{proof}
Define \((Af)(S)=\sum_{i\in I} f(S\triangle\{i\})\). The operator \(A+n\,\mathrm{Id}\) has multiplier \(2n-4j(c)\). Its powers of orders \(0,\ldots,m\) applied to \(a\) therefore span \(\mathcal F\mathcal U_m\). Applied to \(a\) it vanishes below layer \(r\) and takes the value \(2d(-1)^r\) there. Each further application moves the first nonzero layer down by precisely one, since at level \(l<r\) there are \(n-l\) neighbors in level \(l+1\). Thus the first \(m+1\) iterates, starting with \(a\), form a basis of the radial tables proportional to \(a\) through layer \(r-m\). The same space has the proposed basis by \eqref{eq:witness} and \eqref{eq:single}. Dropping the zero readings in \eqref{eq:freeformula} gives the upper bound. The sum of the indicated \(D_s\) attains it in \eqref{eq:dual}.

For \(s/r\to x\), Stirling's formula gives \(W_s^{1/r}\to\exp(\mathfrak h(x)+x\log2)\), including \(s=d\) by direct evaluation. The sum differs from its largest term by at most a factor \(d\). The exponent on \([1-\lambda,1]\) has its unconstrained maximum at \(2/3\), giving the assertion.
\end{proof}

If \(D_s\in\mathcal R\) for just one \(s=2r/3+o(r)\) along a sequence, \eqref{eq:single} already forces the exponential base \(3\). There is a quantitative version. Put \(K_r=2\cdot3^r-1\) and let \(\|f\|_Y=\max_{1\le |J|\le d}|y_J(f)|\). For \(U\subseteq[d]\),
\begin{equation}\label{eq:distance}
 \operatorname{dist}_Y\left(\sum_{s\in U}D_s,\mathcal R\right)
 \ge \frac{\sum_{s\in U} W_s-\kappa_d(\mathcal R)}{K_r+\kappa_d(\mathcal R)}.
\end{equation}
Indeed if a table in \(\mathcal R\) approximates the sum with error \(\varepsilon\), its target is at least \(\sum_{s\in U}W_s-K_r\varepsilon\) by \eqref{eq:freeformula}, and at most \((1+\varepsilon)\kappa_d(\mathcal R)\) by \eqref{eq:dual}. Close to the highest layers, a different obstruction will be needed.

%% file: arithmetic.tex
\section{The arithmetic input and the location of zeros}\label{sec:prime}

The energies in \eqref{eq:energy} count zeros on a line. An explicit
formula over the whole strip raises a support question before it
can be applied to those energies. We specify the
external result that supplies this step. The argument is that of
Alp\"oge and Claude \cite{AC}, in the shorter treatment of Sernau and
collaborators \cite{Sernau}. For the one-sided criterion compare
Banks \cite[Theorem~1.2, Lemma~3.1 and Proposition~3.2]{Banks}.
We include the reduction, with a quadratic large sieve proof of the
choice of a twist, to make the quantifiers and the multiplicities explicit.

\subsection{A one-sided estimate}
Let \(Q\) be a positive multiple of \(18480\), and let \(\ell\) be any
prime congruent to \(Q/2-1\pmod Q\). This is a reduced residue class,
and \(\ell\equiv7\pmod8\). Write \(\xi_\ell(a)=(a/\ell)\) for the
Legendre symbol. For \(q=1,Q\) put
\[
 \begin{aligned}
 \lambda_q(a)&=\mathbf1_{a\equiv1\bmod q}\Lambda(a)(1-\xi_\ell(a)),\\
 R_q(x)&=\sum_{a\le x}\lambda_q(a)
       \left(\frac1a-\frac1x\right)-\frac{\log x}{\varphi(q)}-c_q.
 \end{aligned}
\]
Here \(\Lambda\) is the von Mangoldt function and \(c_q\) is the unique
constant for which \(R_q(x)\to0\). Indeed, the quantitative prime
number theorem for the fixed modulus \(q\ell\), with the powers of
\(\ell\) treated separately, gives
\(\sum_{a\le x}\lambda_q(a)=x/\varphi(q)+O_{q,\ell,N}(x(\log x)^{-N})\)
for every \(N\). Integrating against \(x^{-2}\) gives the constant
and, on increasing \(N\), the bound
\begin{equation}\label{eq:log-pnt}
 |R_q(x)|\ll_{q,\ell,N}(\log x)^{-N}.
\end{equation}
For the prime number theorem see \cite{Davenport}, and for the
normalization of \(R_q\) see \cite{Sernau}.

\begin{theorem}[Alp\"oge--Claude, paired estimates]\label{thm:prime-input}
For each fixed \(Q,\ell\) as above, each \(0<\eta<1/100\), and each
sufficiently large integer \(x\), there are positive integers \(x_1,b,m\)
for which
\begin{align}
 R_Q(x)&\le \varphi(Q)\frac{(\log b)^6}{m}
                +|R_Q(x_1)|+(\log b)|R_1(x_1)|,\label{eq:prime-pair}\\
 \log b&\le 2x^\eta,\qquad m\ge\sqrt{x},\qquad
 \log x_1\ge x^{\eta/12}.\label{eq:prime-scales}
\end{align}
\end{theorem}

Here and below we cite Theorem~\ref{thm:prime-input} as an external
theorem. We describe precisely how its two parts fit together in
\cite{Sernau}. The fixed parameters there are \(q_0=Q\) and
\(d_{\rm aux}=\ell\), subject to \(18480\mid Q\), primality of \(\ell\),
\(Q\mid2(\ell+1)\) and \(Q\nmid\ell+1\). The last two conditions
are equivalent to our congruence. The estimate \eqref{eq:prime-pair}
holds for admissible data. The existence assertion produces
\emph{the same data} with \eqref{eq:prime-scales}. Admissibility imposes further conditions beyond these three bounds.

For clarity, the auxiliary objects quantified out of this formulation
are as follows. Put \(K=\mathbb Q(\sqrt{-\ell})\). The auxiliary ranks
\(m=2^a\), \(r'=3^{a'}\), with \(a,a'\ge1\), are in
\([\sqrt{x},2\sqrt{x}]\) and \([x^5,3x^5]\), respectively. Set
\[
 \begin{gathered}
 s=22a\le32\log x,\qquad l_0=3^{\lfloor\log_3 s\rfloor+4},\\
 h=3l_0\,2^s,\qquad q_1=Qh,\qquad q_2=(Q\ell)^{s+6}.
 \end{gathered}
\]
The integral scales satisfy \(q_1x_1\mid b\) and
\[
 \begin{gathered}
 10^{12}C_{Q,\ell}\le\log\log b,\qquad
 100\log\log b\le\log x,\qquad 6\log\log x_1\le\log\log b,\\
 10^6\log x\le\log x_1,\qquad 10^6\log x_1\le\log b,
 \end{gathered}
\]
where \(C_{Q,\ell}\) is the fixed parameter bound of \cite{Sernau}.
Among the infinite places of \(E=K(\zeta_{q_1})\), identified with
\((\mathbb Z/q_1\mathbb Z)^\times\) by fixing the embedding of \(K\),
a set \(\Phi_b\) lies over \(-1\bmod Q\) and satisfies
\(|\Phi_b|\log b\ge h\). For each prime \(p\le (r'+1-m)5r'\) and
\(0<i<j<l_0\), no three of its members \(\sigma,\tau,\nu\), even
with repetition, have
\(\tau/\sigma=\pm p^i,\ \nu/\sigma=\pm p^j\) modulo the prime-to-\(p\)
part of \(q_1\), with independent signs. The weights on the places
are \(b\) on \(\Phi_b\) and \(xb/x_1\) elsewhere. Write \(\bar\kappa\)
for their geometric mean. Two distinct primes in \([b^{10},b^{11}]\)
have product \(M=\alpha\bar\alpha\) with \(\alpha\in\mathcal O_K\).
A prime \(N=\pi_N\bar\pi_N\), with \(\pi_N\in\mathcal O_E\), satisfies
\[
 0\le \log N-
 \log\!\left(\bar\kappa^m
       \left(\frac{M\operatorname{rd}(E)}{2\pi}\right)^{m-1}
       b^{-15/2}\right)\le\sqrt{\log b},
\]
where \(\operatorname{rd}\) denotes the root discriminant. All three
primes are \(1\bmod q_2^2\). The construction takes
\(x_1=\lfloor\exp(x^{\eta/6})\rfloor\), the least eligible powers for
the two ranks, and the least multiple of \(q_1 x_1\) exceeding
\(\exp(x^\eta)\) for \(b\). It supplies the places, primes and norm
identities simultaneously. None is prescribed by the spectral table.

\begin{corollary}\label{cor:prime}
For every such pair \(Q,\ell\) and every \(\beta>1/2\), there is
\(A=A(Q,\ell,\beta)>0\) such that for all sufficiently large real \(x\),
\begin{equation}\label{eq:one-sided}
                         R_Q(x)\le A x^{\beta-1}.
\end{equation}
\end{corollary}
\begin{proof}
Choose \(\eta\) with \(6\eta<\beta-1/2\) in the range of the theorem.
In \eqref{eq:log-pnt} take \(N\ge24/\eta\). Each remainder at \(x_1\)
is \(O(x^{-2})\) before multiplication by any factor. The first term
in \eqref{eq:prime-pair} is \(O_Q(x^{-1/2+6\eta})\). Between successive
integers the derivative of the continuous function \(R_Q\) is
\(O(1/x)\), since \(\sum_{a\le x}\lambda_Q(a)\le2\sum_{a\le x}\Lambda(a)
\ll x\). This proves the assertion.
\end{proof}

\subsection{A simultaneous choice in a fixed rectangle}
\begin{lemma}\label{lem:twist}
Fix \(Q\), \(1/2<\beta<1\) and \(H>0\). Except for
\(O_{Q,\beta,H}(X^{1-\delta})\) primes \(\ell\in(X,2X]\), for some
\(\delta>0\), every character \(\psi\bmod Q\) satisfies
\begin{equation}\label{eq:twist-rect}
 L(s,\psi\xi_\ell)\ne0\qquad
       (\beta\le\Re s\le1,\quad |\Im s|\le H).
\end{equation}
In particular, such a prime can be chosen in the class \(Q/2-1\bmod Q\).
\end{lemma}
\begin{proof}
Choose \(1/2<\sigma_0<\beta\) and a bounded open rectangle containing
the displayed compact rectangle, with real parts greater than \(\sigma_0\).
Choose \(0<\theta<1/3\) small enough that
\[
 \tfrac12-(1-2\theta)\sigma_0+\theta(1-\sigma_0)<0 .
\]
Let \(Y=\lfloor X^{1-2\theta}\rfloor\), \(Z=\lfloor X^\theta\rfloor\).
For large \(X\) the conductor of \(\omega=\psi\xi_\ell\) is divisible
by \(\ell\). The P\'olya--Vinogradov inequality \cite{Davenport} gives
\(\left|\sum_{a\le t}\omega(a)\right|\ll_Q\sqrt X\log X\)
uniformly in \(t\). Partial summation on the larger rectangle gives
\[
 L(s,\omega)=\sum_{a\le Y}\omega(a)a^{-s}
          +O_{Q,H,\sigma_0}(X^{1/2}\log X\,Y^{-\sigma_0}).
\]
We may take the larger rectangle inside \(|\Im s|<H+1\).
For an imprimitive character, inclusion--exclusion involves only
primes dividing the fixed \(Q\). Multiply by
\(M(s,\omega)=\sum_{b\le Z}\mu(b)\omega(b)b^{-s}\), of size
\(O_{\sigma_0}(Z^{1-\sigma_0})\). Since \(Z<Y\), M\"obius
cancellation gives, for some \(\delta_1>0\),
\[
 L(s,\omega)M(s,\omega)-1
    =\sum_{Z<a\le YZ} c_a\psi(a)a^{-s}(a/\ell)+O(X^{-\delta_1}),
 \qquad |c_a|\le\tau(a),
\]
where \(\tau\) is the divisor function. Even terms vanish as \(2\mid Q\).
Write \(a=tu^2\) with \(t\) odd and squarefree. Since \(YZ<X<\ell\),
the factor \((u^2/\ell)\) is \(1\). The coefficients \(A_t(s)\) of
\((t/\ell)\) after grouping are thus independent of \(\ell\).
For \(0<\lambda<\sigma_0-1/2\) and \(\varepsilon>0\) we obtain
\[
 \sum_t |A_t(s)|^2
 \ll_\varepsilon X^{2\varepsilon}Z^{-2\lambda}
    \sum_{t,u,v\ge1} (tuv)^{-2(\sigma_0-\lambda)}
 \ll_{\varepsilon,\lambda,\sigma_0} X^{2\varepsilon}Z^{-2\lambda}.
\]
Indeed, both \(tu^2\) and \(tv^2\) exceed \(Z\), and
\(\tau(a)\ll_\varepsilon a^\varepsilon\).

Extend the sum of squares over the primes to all odd squarefree moduli
at most \(2X\) \emph{after} grouping. Heath-Brown's quadratic large
sieve \cite[Theorem~1]{HB} bounds it by
\[
 \sum_{\substack{X<\ell\le2X\\ \ell\ {\rm prime}}}
   \left|\sum_t A_t(s)(t/\ell)\right|^2
 \ll_\varepsilon (2XYZ)^\varepsilon(2X+YZ)\sum_t |A_t(s)|^2 .
\]
Taking \(\varepsilon\) sufficiently small and restoring the truncation
error bounds the sum of \(|LM-1|^2\) by \(O(X^{1-\delta})\), uniformly
on the larger rectangle. Integrate there with respect to area.
If \(L\) vanishes in the smaller rectangle, the integrand is \(1\)
at a point about which a disk of fixed radius fits in the larger
rectangle. The submean inequality gives a fixed positive lower bound
for this prime's integral. Summing over the finitely many \(\psi\)
proves the exceptional-set bound. The specified class contains
\(\asymp_Q X/\log X\) primes by the prime number theorem in progressions.
\end{proof}

\subsection{From the sign of a residue to the whole table}
\begin{proposition}\label{prop:location}
For every prime table \(p\), all the zeros of every \(L(s,\chi_{D_c})\)
in \(0<\Re s<1\) have real part \(1/2\), including for \(D_c=1\).
\end{proposition}
\begin{proof}
Keep the common modulus \(Q=18480\prod_{i=1}^{2r}p_i\) fixed.
Take \(1/2<\beta<1\) and \(H>0\), then choose a single \(\ell\) as in
Lemma~\ref{lem:twist} in the required class. For \(\Re s>1\),
character orthogonality and termwise integration give
\begin{align*}
 U_Q^*(s)
   &=\sum_{a\ge1}\lambda_Q(a)a^{-s}
    =\frac1{\varphi(Q)}\sum_{\psi\bmod Q}
       \left(\frac{L'}L(s,\psi\xi_\ell)-\frac{L'}L(s,\psi)\right),\\
 F(s)&=\int_1^\infty R_Q(x)x^{-s}\,dx
   =\frac{U_Q^*(s)}{s(s-1)}-\frac1{\varphi(Q)(s-1)^2}
                              -\frac{c_Q}{s-1}.
\end{align*}
Indeed \(\int_a^\infty(1/a-1/x)x^{-s}\,dx=a^{-s}/(s(s-1))\).
The principal character accounts for the pole of \(U_Q^*\) at \(1\),
of residue \(1/\varphi(Q)\). The double pole of \(F\) cancels and
\(\lim_{s\downarrow1}(s-1)F(s)=0\) by \(R_Q(x)\to0\). Thus \(1\)
is removable and \(c_Q\) is the value at \(1\) of
\(U_Q^*(s)-s/(\varphi(Q)(s-1))\), as in \cite{Sernau}.
Elsewhere in \(\Re s>0\) there are at most simple poles, with residues
\begin{equation}\label{eq:residue}
 \operatorname{Res}_{s=\rho} F(s)=
 \frac{\displaystyle\sum_{\psi\bmod Q}
       \bigl(\operatorname{ord}_\rho L(s,\psi)-
             \operatorname{ord}_\rho L(s,\psi\xi_\ell)\bigr)}
      {\varphi(Q)\rho(1-\rho)} .
\end{equation}

By Corollary~\ref{cor:prime} the Mellin transform \(G(s)=A/(s-\beta)-F(s)\)
has an eventually nonnegative kernel \(Ax^{\beta-1}-R_Q(x)\).
Discarding an initial interval changes \(G\) by an entire function.
If the abscissa of convergence \(\sigma_c\) were greater than \(\beta\),
it would be at most \(1\) and would be a singularity. Indeed, otherwise
a Taylor disk about a real point just to its right would extend past
\(\sigma_c\). Expanding to the left inserts the nonnegative factors
\((\log x)^j/j!\) into the integral. Monotone convergence would then
give convergence to the left of \(\sigma_c\).

We have excluded a singularity at \(1\). For
\(\beta<\sigma_c<1\), \eqref{eq:twist-rect} and \eqref{eq:residue}
would give any genuine pole of \(G\) there strictly negative residue.
The integral on the tail would tend to \(-\infty\) from the right,
contrary to nonnegativity. Hence \(F\) is holomorphic for \(\Re s>\beta\).
In the rectangle \eqref{eq:twist-rect} with \(\Re s>\beta\), the
untwisted multiplicities at any point other than \(1\) therefore sum
to zero. Each is nonnegative.

For any proposed untwisted zero to the right of the line in the
strip, choose \(\beta\) below its real part and \(H\) above its absolute
height. The auxiliary prime may depend on both. The untwisted functions
are fixed. Each \(\chi_{D_c}\) induces a character modulo \(Q\), and
the extra Euler factors have no zeros in \(\Re s>0\). The functional
equations of the primitive real characters, including that for \(\zeta\),
exclude the other half of the strip.
\end{proof}

\section{The spectral space of a window}\label{sec:span}

For \(c\subseteq[2r]\) write \(D=D_c\). Each nonempty product is a
positive fundamental discriminant. Its Jacobi character is primitive,
real and even, since each of its prime components is nontrivial and the
moduli are coprime. For \(D=1\) we use \(\zeta\). Write \(m_D(\gamma)\)
for the analytic order used in \eqref{eq:energy}. All sums over ordinates
below run over distinct real ordinates of zeros, with multiplicities
inserted explicitly.

\subsection{One curve for the common profile}
Write \(U(t)=(U_{D_c}(t))_c\) for the even curve defined by
\[
 U_D(t)=\sum_\gamma m_D(\gamma)\frac{1-\cos(\gamma t)}{\gamma^2},
 \qquad
 \left.\frac{1-\cos(\gamma t)}{\gamma^2}\right|_{\gamma=0}
       =\frac{t^2}{2}.
\]
The classical zero count \(O_D(Y\log(2Y))\) up to absolute height
\(Y\ge1\), together with discreteness on bounded intervals, gives
\(\sum_{\gamma\ne0}m_D(\gamma)/\gamma^2<\infty\)
\cite{Davenport}. Thus the series converges absolutely and locally
uniformly, and the energies of smooth compactly supported profiles
are finite.

\begin{lemma}\label{lem:curve}
For every \(p\) and \(T>0\),
\begin{equation}\label{eq:curve}
       V_{p,T}=\operatorname{span}_{\mathbb R}\{U(t):0<t<T\}.
\end{equation}
This identity uses only the zeros on the line.
\end{lemma}
\begin{proof}
For \(0<t<T\) convolve \(\mathbf1_{[0,t]}\) with a nonnegative smooth
approximate identity of total mass \(1\) and support in
\([-\epsilon,\epsilon]\), with \(t+2\epsilon<T\).
The same convolution is used in every coordinate. The multiplier
has modulus at most \(1\) and tends to \(1\). Half the squared modulus
of the Fourier transform of the interval is exactly the displayed
summand without \(m_D(\gamma)\), also at \(0\). Dominated convergence
and closedness of a finite-dimensional span give \(U(t)\in V_{p,T}\).

Conversely, for any allowed profile \(k\),
\[
 Q(k)=-\frac12\iint_{\mathbb R^2} k'(x)k'(y)U(x-y)\,dx\,dy .
\]
Indeed, \(\int k'=0\) removes the constant part, and the cosine
integral is \(|\widehat{k'}(\gamma)|^2=\gamma^2|\widehat k(\gamma)|^2\).
For the central term use \(\int xk'(x)\,dx=-\int k(x)\,dx\).
Local uniform convergence justifies the calculation. All relevant
differences lie in \((-T,T)\), and \(U(0)=0\). Every linear functional
annihilating the right side of \eqref{eq:curve} therefore annihilates
\(Q(k)\).
\end{proof}

\subsection{Eliminating the common gamma factor}
Set
\[
 \Gamma_{\mathbb R}(s)=\pi^{-s/2}\Gamma(s/2),\qquad
 \Xi_D(s)=[s(s-1)]^{\mathbf1_{D=1}}
       D^{s/2}\Gamma_{\mathbb R}(s)L(s,\chi_D).
\]
The standard continuation, functional equation and growth estimates
for primitive Dirichlet functions \cite{Davenport,DLMF} make \(\Xi_D\)
entire of order one. For \(D=1\) the two poles are removed. The Euler product to the right
of \(1\), classical nonvanishing on \(\Re s=1\) (after pole removal)
and reflection exclude all zeros outside the open strip. The zeros of
\(\Xi_D\) are exactly the nontrivial zeros, with their original orders. By Proposition~\ref{prop:location} all
of them occur in our sum. In the variable \(z=s-1/2\), pairing the
opposite factors of the Hadamard product leaves
\[
 \Xi_D(1/2+z)=C_D e^{b_D z}z^{m_D(0)}
       \prod_{\gamma>0}\left(1+\frac{z^2}{\gamma^2}\right)^{m_D(\gamma)} .
\]
Here \(m_D(0)=0\) if the centre is regular and nonzero. The functional
equation gives \(b_D=0\). Thus for \(y>1/2\),
\[
 y^2\int_0^\infty e^{-yt}U_D(t)\,dt
   =\sum_\gamma m_D(\gamma)\frac{y}{y^2+\gamma^2}
   =\frac{\Xi_D'}{\Xi_D}(1/2+y).
\]
In particular a zero at the centre contributes \(m_D(0)/y\).

Put \(P_0(t)=4(e^{t/2}+e^{-t/2}-2)\), \(J(t)=U_1(t)-P_0(t)\) and
\(a_q(j)=(\log q)q^{-j/2}\). Subtracting the identity for \(D=1\)
cancels the gamma factor. The Euler series are absolutely convergent
at \(1/2+y\), so for \(t\ge0\) we get
\begin{equation}\label{eq:hinge}
 \begin{aligned}
 U_D(t)={}&J(t)+\mathbf1_{D=1}P_0(t)+\tfrac12t\log D\\
          &+\sum_{\substack{q\ {\rm prime}\\ j\ge1}}
           a_q(j)(1-\chi_D(q)^j)(t-j\log q)_+ .
 \end{aligned}
\end{equation}
In fact \(y^2\) times the Laplace transforms of \(P_0\) and
\((t-j\log q)_+\) are, respectively,
\((y-1/2)^{-1}+(y+1/2)^{-1}\) and \(q^{-jy}\).
This proves \eqref{eq:hinge} by uniqueness of the Laplace transform.
The sum is locally finite, both sides are continuous and of exponential
order, and the transform of the sum converges absolutely for \(y>1/2\).

\begin{theorem}[The exact window space]\label{thm:span}
In character coordinates let \(\mathbf1\) be the constant vector,
\(\delta_0\) the unit vector of the trivial character,
\(L=(\log D_c)_c\), and \(X(q,j)=(\chi_{D_c}(q)^j)_c\).
For every \(p\) and every \(T>0\),
\begin{equation}\label{eq:actual-span}
 V_{p,T}=\operatorname{span}_{\mathbb R}
 \bigl\{\mathbf1,\delta_0,L,\ X(q,j):q\ {\rm prime},\
                          j\ge1,\ j\log q<T\bigr\}.
\end{equation}
\end{theorem}
\begin{proof}
One inclusion follows from \eqref{eq:curve} and \eqref{eq:hinge}.
For the converse, let \(\lambda\) annihilate \(U(t)\) on \((0,T)\).
For \(0<t<\min(T,\log2)\) no prime power can contribute, so
\[
 0=\lambda(\mathbf1)J(t)+\lambda(\delta_0)P_0(t)
                              +\tfrac12t\lambda(L).
\]
As \(t\downarrow0\), \(J(t)/t\to+\infty\). Indeed, by the
Riemann--von Mangoldt formula and Proposition~\ref{prop:location},
there are \(\gg t^{-1}\log(1/t)\) zeta zeros, counted with multiplicity,
with \(0<|\gamma|\le1/t\). Each contributes at least \(t^2/4\) to
\(U_1(t)\), all other terms are nonnegative, and \(P_0(t)=O(t^2)\).
Dividing by \(t\) first forces \(\lambda(\mathbf1)=0\), then
\(\lambda(L)=0\). Positivity of \(P_0(t)\) for \(t>0\) gives
\(\lambda(\delta_0)=0\).

What remains is piecewise linear. Unique factorization separates the
breaks at the distinct prime powers. The jump of slope at \(j\log q<T\)
is \(-a_q(j)\lambda(X(q,j))\), so each such coefficient vanishes.
A break exactly at \(T\) contributes the zero function on the open
window. The two annihilators agree, which proves the claim.
\end{proof}

\subsection{Point and edge generators}
We use the folded indexing \(\mathcal X\) of \eqref{eq:model-span}.
For \(S\subseteq I\), its vector of basis bits is
\[
 \epsilon_i(S)=\mathbf1_{i\in S}+\mathbf1_{v\in S}\pmod2
       \quad(1\le i\le2r).
\]
It is unchanged by complementation, and identifies \(\mathcal X\)
bijectively with \(\mathbb F_2^{2r}\). We regard a bit vector as its
short representative when indexing \(e_S\).

\begin{proposition}\label{prop:walsh}
Put \(u=\sum_{i=1}^{2r}(\log p_i)e_{\{i\}}\). For every window the
table space is
\begin{equation}\label{eq:point-edge}
 R_{p,T}=\operatorname{span}_{\mathbb R}
 \{\mathbf1,e_\varnothing,u,\ e_S\ (S\in\mathcal M),\
                          e_S+e_U\ (\{S,U\}\in\mathcal E)\}.
\end{equation}
The marks \(\mathcal M\) and edges \(\mathcal E\) are given by the
following rules. Repeated generators may be discarded.
\begin{enumerate}
\item A prime \(q\nmid\prod_i p_i\) with \(\log q<T\) marks the
point whose \(i\)-th bit is \(\mathbf1_{(q/p_i)=-1}\).
The prime \(2\) marks only the origin.
\item A prime \(p_i\) with \(\log p_i<T\) gives the edge in
direction \(i\) having bits
\(m_{ij}=\mathbf1_{(p_i/p_j)=-1}\) for \(j\ne i\).
It also marks \(\{i\}\) if \(2\log p_i<T\).
\end{enumerate}
In particular \(m_{ij}=m_{ji}\), and at most \(2r\) edges occur,
each in a different basis direction.
\end{proposition}
\begin{proof}
The unnormalized Walsh transform sends \(X_S\) to
\(4^r e_{\rho(S)}\), \(\mathbf1\) to \(4^r e_\varnothing\), and
\(\delta_0\) to the constant table. Since
\(L=\tfrac12\sum_i(\log p_i)(\mathbf1-X_{\{i\}})\), its only
additional direction is \(u\). For an unramified prime the odd powers
give the same character wave and the even powers give \(\mathbf1\).
All \(p_i\equiv1\bmod8\), so \(2\) splits completely.

For \(q=p_i\) the value on \(c\ni i\) vanishes. If \(S\) has the
specified bits and bit \(i\) zero, the odd-power column is
\((X_S+X_{S\triangle\{i\}})/2\) and the even-power column is
\((\mathbf1+X_{\{i\}})/2\). The latter supplies the singleton once
the square enters. The former supplies the sum of the endpoints,
even when both fold to layer \(r\). Quadratic reciprocity gives
the symmetry. These exhaust \eqref{eq:actual-span}.
\end{proof}

\subsection{Prescribing a window}
\begin{proposition}\label{prop:crt}
Let \(\mathcal M\subseteq\mathcal X\setminus\{\varnothing\}\) be
nonempty. Match its members bijectively with the first
\(|\mathcal M|\) odd primes \(q\), writing \(S(q)\) for the matched
point and \(B\) for the last prime. There are distinct primes
\(p_i>B\), all \(1\bmod8\), such that with \(T=\log(B+1)\),
\begin{equation}\label{eq:crt-space}
 R_{p,T}=\operatorname{span}_{\mathbb R}
       \{\mathbf1,e_\varnothing,u,\ e_S:S\in\mathcal M\}.
\end{equation}
Each \(p_i\) may be made arbitrarily large with all the other primes
held fixed. If the columns \((\epsilon_i(S(q)))_q\) are distinct,
one may initially achieve \(\max_i\log p_i=O(B)\).
\end{proposition}
\begin{proof}
For the assigned signs it is necessary and sufficient, among distinct
primes \(p_i>B\) congruent to \(1\bmod8\), that
\[
                         (p_i/q)=(-1)^{\epsilon_i(S(q))}
                  \qquad(q\le B,\ q\ {\rm odd\ prime}).
\]
Indeed, quadratic reciprocity exchanges \(p_i\) and \(q\).
For each \(i,q\) choose a nonzero residue of the required sign.
The Chinese remainder theorem combines these with \(1\bmod8\)
into a reduced class modulo \(8\prod_{3\le q\le B,\ q\ {\rm prime}}q\).
Dirichlet's theorem supplies infinitely many choices in each class.
Every odd prime up to \(B\) divides the modulus, so every chosen
prime exceeds \(B\). Distinct sign columns give distinct classes.
The logarithm of the modulus is \(O(B)\), and Linnik's theorem
\cite{Linnik} then gives the asserted size for the least primes.
By Proposition~\ref{prop:walsh}, all prime powers in the window have
now been accounted for. Changing one prime within its class preserves
the marks and the absence of edges. The conductor vector \(u\) changes
with that prime.
\end{proof}

If \(|\mathcal M|\asymp4^r\) and the columns are distinct, the prime
number theorem gives \(B\asymp r4^r\) and
\(T=r\log4+\log r+O(1)\). For the initial least-prime choices the
multiquadratic field \(F=\mathbb Q(\sqrt{p_1},\ldots,\sqrt{p_{2r}})\)
has degree \(4^r\) by the valuations at the \(p_i\), and the
conductor--discriminant formula \cite[Theorem~3.11]{Washington} gives
\[
 \log|\operatorname{disc}F|=\sum_c\log D_c
           =\frac{4^r}{2}\sum_i\log p_i=O(r^2 16^r).
\]
For a prescribed large lower bound on one prime we can replace its
condition modulo \(8\) by \(p_i\equiv1\bmod 2^a\), \(a\ge3\).
The least such prime in the combined class satisfies \(p_i>2^a\)
and \(\log p_i=O(B+a)\), again by \cite{Linnik}.

%% file: rigidity.tex
\section{What reciprocity forces on an arbitrary window}\label{sec:rigidity}

We now use only the form \eqref{eq:point-edge} of a table space \(\mathcal R\) and the symmetry of the bits \(m_{ij}\). The window may distinguish every pair of labels. We cannot assume that averaging an exact formula over label permutations preserves exactness.

\subsection{The ramification graph}
Put an edge between the two points in each pair of \(\mathcal E\) and mark \(\mathcal M\cup\{\varnothing\}\). Isolated points are retained.

\begin{lemma}\label{lem:star}
Every component with an edge is a star. For a single edge, choose either endpoint as center. The other vertices of the star all have the same short cardinality, differing from that of the center by at most one. Equality of the two cardinalities is possible only at level \(r\).
\end{lemma}
\begin{proof}
Edge directions are distinct basis vectors, so there is no cycle. At a common endpoint \(x\) of edges \(i,j\) we have \(x_i=m_{ji}=m_{ij}=x_j\). A three-edge path with successive directions \(i,j,k\) would have internal points \(x,y\) differing only at \(j\). But
\[
 x_j=x_i=y_i=m_{ki}=m_{ik}=x_k=y_k=y_j,
\]
a contradiction. This proves the star assertion. At the center all outgoing bits coincide, so each step changes the ordinary Hamming weight in the same direction. Folding applies \(l\mapsto\min(l,n-l)\), whose only equal consecutive values are at \(r,r+1\).
\end{proof}

Equivalently, edges \(i,j\) meet when their two rows agree outside columns \(i,j\), the equal-neighborhood relation of \cite{Lampis}. The layer conclusion uses the folded geometry as well. It permits a finite membership test. For each component \(H\) with no mark take a bipartition sign \(\sigma_H\) and form \(\tau_H(f)=\sum_{S\in H}\sigma_H(S)f(S)\). Let \(\tau\) collect these numbers. Then
\begin{equation}\label{eq:membership}
 f\in\mathcal R\quad\Longleftrightarrow\quad
 \tau(f)=\gamma\tau(\mathbf1)+\eta\tau(u)
 \quad\text{for some }\gamma,\eta\in\mathbb R .
\end{equation}
Indeed, the annihilator of the point and edge generators consists of multiples of these signs, separately on each unmarked component, and is zero on a marked component. This proves \eqref{eq:membership} by taking the orthogonal complement. The two scalars must work on all components at once.

For rational \(f\), membership can be decided over the rationals despite the logarithms in \(u\). Pass to the quotient by \(\tau(\mathbf1)\) and indicate images by bars. If \(\bar f=0\) we are done. Otherwise we require \(\bar u\ne0\) and \(\bar f\wedge\bar u=0\). Unique factorization makes the \(\log p_i\) rationally independent. Thus among the images \(\bar e_{\{i\}}\) for \(i\in[2r]\), at least one must be nonzero and all must be collinear with \(\bar f\). These conditions also suffice.

\subsection{From an arbitrary formula to a polynomial}
Suppose \(r\ge4\) and \(a\in\mathcal R\). Write \(\Gamma\) for all possible \(\gamma\) in \eqref{eq:membership} with \(f=a\). This set is either a singleton or the whole line. For a depth-\(d\) formula of cost \(M\) put
\begin{align}
 \mathcal A(x)&=\sum_{1\le |J|\le d} b_J\prod_{i\in J}\frac{1+x_i}2-1
        =\sum_{|S|\le d}a'_S\prod_{i\in S}x_i,\label{eq:multi}\\
 c_j&=\sum_{|J|=j} b_J,\quad P(z)=\sum_{j=1}^d c_j z^j,\quad
 p(w)=\mathcal A(w,\ldots,w)=\sum_{j=0}^d A_jw^j .
 \label{eq:diag}
\end{align}
Here \(\mathcal A\) denotes an ordinary multiaffine polynomial. The coefficient vector of the residual functional on the short representatives is
\begin{equation}\label{eq:fold}
 b'_S=a'_S+\mathbf1_{|S|=r}a'_{S^c},\qquad
 B_j'=\sum_{|S|=j}b'_S=A_j+\mathbf1_{j=r}A_d ,
\end{equation}
where absent coefficients are zero. Exactness is \(b'\perp\mathcal R\). In particular \(P(1)=P(1/2)=1\), by testing the constant table and \(e_\varnothing\). Testing \(D_d=2^r a\) gives \(c_d=(-1)^r2^r\), hence
\begin{equation}\label{eq:beta}
 A_0=0,\qquad A_d=\beta:=(-1)^r/2,\qquad
 \sum_{j=0}^r B_j'=\sum_{j=0}^r (-1)^j B_j'=0 .
\end{equation}
It is the \emph{unfolded} coefficient \(A_d\) that is fixed.

Define \(L_r^\pm\) by minimizing \(\sum_{j=1}^d|c_j|\) subject to \(\deg P\le d\), \(P(0)=0\), \(P(1)=P(1/2)=1\), \(A_d=\beta\), and the corresponding equation
\begin{equation}\label{eq:two-problems}
 \begin{aligned}
 (+)\qquad &[p(w)+(-1)^d p(-w)]/2=\beta w^d,\\
 (-)\qquad &[p(w)+(-1)^r p(-w)]/2=-\beta w^r.
 \end{aligned}
\end{equation}
Both problems admit \(p(w)=\beta(w^d-w^r)\), and both minima exist by compactness of bounded sublevel sets. The positive case is precisely \eqref{eq:main}.

\begin{theorem}\label{thm:reduction}
For every such \(\mathcal R\) and every exact formula at depth \(d\), the following implications hold with absolute constants.
\begin{align}
 (-1)^r\in\Gamma &\ \Longrightarrow\ P\text{ satisfies }(+),\quad M\ge L_r^+,\label{eq:lowerplus}\\
 (-1)^d\in\Gamma &\ \Longrightarrow\ P\text{ satisfies }(-),\quad M\ge L_r^-,\label{eq:lowerminus}\\
 \Gamma\not\subseteq\{-1,1\}
 &\ \Longrightarrow\ M\ge 3^r\exp\{-O(\sqrt r\log(r+2))\}.\label{eq:lowerother}
\end{align}
\end{theorem}

\begin{proof}
Fix a representation of \(a\) with constant coefficient \(\gamma=\pm1\). On a component \(H\) containing only layers \(2\) and above, the restriction of \(a-\gamma\mathbf1\) is spanned by its marks and edge sums, as \(u\) vanishes there. Pairing with the residual gives
\[
 \sum_{S\in H}\bigl((-1)^{|S|}-\gamma\bigr)b'_S=0.
\]
If \(j\ge3\) and \((-1)^j=-\gamma\), every component meeting level \(j\) lies in at most two consecutive layers by Lemma~\ref{lem:star}. Only its level \(j\) contributes to the last sum, with a common nonzero multiplier. Thus \(B'_j=0\). By \eqref{eq:beta} each parity has sum zero and \(B'_0=0\). This also kills the one remaining positive level of that parity, either 1 or 2. For \(\gamma=(-1)^r\) this gives the plus constraint. For \(\gamma=(-1)^d\) we have \(B'_r=0\), hence \(A_r=-A_d\), giving the minus constraint. In either case \(\sum_j|c_j|\le M\).

Now take \(\gamma\notin\{-1,1\}\). Apart from the origin, singletons and the endpoints of edges, every point must be marked, since otherwise \(a\) would equal \(\gamma\) there. Let \(Z\) consist of these exceptional points of size strictly less than \(r\). Then \(|Z|\le1+n+4r\), and \(a'_S=0\) for \(|S|<r\) outside \(Z\). We remove these coefficients without disturbing the top degree.

Give multiaffine polynomials the supremum norm on \(\{|1+x_i|\le2\ (i\in I)\}\). The projections \(E_i F=F-F|_{x_i=0}\) commute, have norm at most two and act on a monomial \(x_S\) by the bit \(\mathbf1_{i\in S}\). Put \(N=\sum_i E_i\). For \(U\in Z\) define
\[
 \Delta_U=\sum_{i\in U}(\mathrm{Id}-E_i)+\sum_{i\notin U}E_i,\qquad
 Z_U=\mathrm{Id}-\frac{2(\Delta_U-\mathrm{Id})}{n-1}.
\]
The multiplier of \(\Delta_U\) is \(|S\triangle U|\), and \(\|\Delta_U\|\le2n\). Thus \(Z_U\) has norm at most \(9\) and multipliers in \([-1,1]\) except for \(1+2/(n-1)\) at \(U\). Write \(m=|Z|\), assume \(m>0\), and let \(l=\lceil\sqrt n\log(4m)\rceil\). For the Chebyshev polynomial \(T_l\) take
\[
 H_U=\frac{T_l(Z_U)}{T_l(1+2/(n-1))}.
\]
The denominator is at least \(2m\), since \(\operatorname{arcosh}((n+1)/(n-1))=\log((\sqrt n+1)/(\sqrt n-1))\ge2/\sqrt n\). The recurrence for \(T_l\) gives \(\|T_l(Z_U)\|\le19^l\). The matrix of multipliers of \(H_U\) on \(Z\) has diagonal one and off-diagonal row sums in absolute value less than \(1/2\). Its inverse has maximum absolute row sum at most two. Hence a linear combination \(H\) of the \(H_U\) has multipliers exactly \(1/(d-|S|)\) on \(Z\), with \(\|H\|\le2m\,19^l\). For empty \(Z\) take \(H=0\).

Since \(N\) multiplies by degree, the diagonal restriction of \((\mathrm{Id}+(N-d\,\mathrm{Id})H)\mathcal A\) is \(w^r(\alpha_0+\beta w)\) for some \(\alpha_0\). Its norm on \(|1+w|\le2\) is at most \((M+1)\exp(O(\sqrt r\log(r+2)))\) by \eqref{eq:multi}. At \(-3\) and \(-3+1/r\) the two values of the linear factor differ by a number of modulus \(1/(2r)\). At least one has modulus at least \(1/(4r)\), and \((3-1/r)^r\ge(2/3)3^r\). This proves \eqref{eq:lowerother}, using \(M\ge|c_d|=2^r\).
\end{proof}

We call a window of \emph{plus type} or \emph{minus type} if \(\Gamma=\{(-1)^r\}\) or \(\Gamma=\{(-1)^d\}\), respectively. All remaining admissible windows satisfy \eqref{eq:lowerother}, including every window with more than one possible constant coefficient. No upper bound for an entire type is implicit in this terminology.

%% file: analysis.tex
\section{Sharp bounds for the two polynomial problems}\label{sec:disks}

Write $\|P\|_1=\sum_{j=1}^d|c_j|$ for the coefficient norm and $\|f\|_E=\sup_E|f|$ for a uniform norm. Recall that $d=r+1$, $\beta=(-1)^r/2$, and
\[
 p(w)=P((1+w)/2)-1=\sum_{j=0}^d A_j w^j .
\]
Each problem prescribes one parity component of $p$ as a monomial. Lowering the degree of that monomial by one changes the minimum by a factor of order $\sqrt r$.

\begin{theorem}\label{thm:poly-sharp}
With $C=3\sqrt3/2$, one has
\[
 L_r^+\asymp C^r,\qquad L_r^-\asymp\sqrt r\,C^r .
\]
Both upper bounds can be realized by rational polynomials satisfying the additional equation $A_1=0$.
\end{theorem}

\subsection{The exterior map}\label{subsec:exterior}

Set
\[
 D_-=\{w:|w+1|\le2\},\qquad D_+=-D_-,
 \qquad \mathcal K=D_-\cup D_+ .
\]
The coefficient norm controls $p$ on $D_-$. To use the reflected disk as well, put $q(w)=wp'(w)-sp(w)$, with
\begin{equation}\label{eq:sm}
 (s,m)=
 \begin{cases}
 (d,d-1)&(L_r^+),\\
 (d-1,d)&(L_r^-).
 \end{cases}
\end{equation}
The operator removes the prescribed monomial. Thus $\deg q\le m$ and $q(-w)=(-1)^m q(w)$. In either case, if $M\ge\|P\|_1$, then
\begin{equation}\label{eq:qtrivial}
 \|q\|_{\mathcal K}=\|q\|_{D_-}\le 3d(M+1).
\end{equation}
Indeed $|w|\le3$ and $|p'(w)|\le dM/2$ on $D_-$.

The circles meet at $\pm i\sqrt3$. The map
\[
 h(w)=\frac{w-i\sqrt3}{w+i\sqrt3}
\]
takes their exposed arcs to the rays of arguments $\pm\pi/3$, as one sees by evaluating at $\mp3$. The exterior of $\mathcal K$ goes to the sector $|\arg h|<\pi/3$, since $h(\infty)=1$. Taking the power positive at $1$, we obtain a conformal bijection of the exterior onto the exterior of the unit disk,
\begin{equation}\label{eq:exterior-map}
 \Phi(w)=i\,\frac{1+h(w)^{3/2}}{1-h(w)^{3/2}} .
\end{equation}
It extends homeomorphically to the boundary, is odd, and has the expansion at infinity
\begin{equation}\label{eq:laurent-H}
 \begin{aligned}
 C\Phi(w)&=wH(w^{-2}),\\
 H(v)&=\frac{1-9v+(1+3v)^{3/2}}{2(1-v)}
      =1-\frac54v+O(v^2).
 \end{aligned}
\end{equation}
To obtain the formula, multiply the numerator and denominator after clearing $h$ by the sum of the two $(w\pm i\sqrt3)^{3/2}$ terms near positive infinity. In particular $C$ is the logarithmic capacity of $\mathcal K$. For any polynomial $Q$ of degree at most $m$, the maximum principle applied to $Q/\Phi^m$, including its removable singularity at infinity, gives
\begin{equation}\label{eq:exterior-max}
 |Q(w)|\le\|Q\|_{\mathcal K}|\Phi(w)|^m
 \qquad(w\notin\mathcal K).
\end{equation}

For $x\ge3$ write $\rho(x)=C|\Phi(-x)|/x$ and $u_x=1/\Phi(-x)$. On this ray $C\Phi(-x)=-x\rho(x)$ and $\rho(x)=H(x^{-2})$. Rationalizing gives
\begin{equation}\label{eq:rho-exact}
 1-\rho(x)=
 \frac{5x^2+27}{2x\bigl(x^3+7x+(x^2+3)^{3/2}\bigr)} .
\end{equation}
Thus $0<\rho<1$, $1-\rho\asymp x^{-2}$ and $|u_x|\ll x^{-1}$. We shall repeatedly use, for fixed $j>1$ and $m\ge1$,
\begin{equation}\label{eq:real-moments}
 \begin{aligned}
 \int_3^\infty \rho(x)^m\,\frac{dx}{x^j}
     &\ll_j m^{(1-j)/2},\\
 \int_3^\infty (1-\rho(x)^m)\,dx&\asymp\sqrt m .
 \end{aligned}
\end{equation}
For the first bound majorize $\rho^m$ by $\exp(-cm/x^2)$ and put $v=\sqrt m/x$. For the second, the integrand is comparable to $\min(1,m/x^2)$ by the same exponential bound and Bernoulli's inequality.

\subsection{Two weighted Fourier coefficients}\label{subsec:oscillatory}

Using only the uniform bound \eqref{eq:qtrivial} would cost a factor of $\sqrt d$ in the lower bounds. We extract two coefficients using the original coefficient norm. For context on Fourier norms of nonlinear phases see \cite{Lebedev}. Here we need a bound uniform in the frequency $j$ of each term of $P$, with a phase whose second derivative vanishes at the midpoint of each exposed arc.

Use the coordinate $u=1/\Phi(w)$ and define
\begin{equation}\label{eq:Gdef}
 G(u)=\frac{q(w)}{(C\Phi(w))^m}
      =\sum_{\nu\ge0}g_{2\nu}u^{2\nu},
 \qquad D=(M+1)C^{-m}.
\end{equation}
The function is even and holomorphic on the disk, continuous on its closure, and $\|G\|_\infty\le3dD$ by \eqref{eq:qtrivial}.

\begin{lemma}\label{lem:oscillatory}
Uniformly for both choices in \eqref{eq:sm},
\begin{equation}\label{eq:weighted-est}
 |g_0|+|g_2-g_0|\ll \sqrt d\, D .
\end{equation}
\end{lemma}

\begin{proof}
On the unit circle the means of $G(u)(1-u^2)$ and $G(u)(u^{-2}-1)$ are $g_0$ and $g_2-g_0$, respectively. Both weights $W$ are even and vanish at $u=\pm1$. By symmetry each integral is twice its contribution from the left exposed arc, parametrized by
\[
 w=-1-2e^{i\theta},\qquad
 -2\pi/3<\theta<2\pi/3,\qquad t=\frac{\tan(\theta/2)}{\sqrt3}.
\]
Here $h=e^{i\pi/3}(1+t)/(1-t)$. A continuous argument $\psi=\arg\Phi(w)$ and its derivatives are
\begin{equation}\label{eq:phase}
 \begin{aligned}
 \psi(\theta)&=\frac{\pi}{2}
     +2\arctan\!\left(\left(\frac{1+t}{1-t}\right)^{3/2}\right),\\
 \psi'(\theta)&=\frac{\sqrt3}{2}\sqrt{1-t^2},
 &\psi''(\theta)&=-\frac{t(1+3t^2)}{4\sqrt{1-t^2}} .
 \end{aligned}
\end{equation}
In particular $\psi(0)=\pi$, $\psi'$ is bounded and monotone on each half of the arc, and $|\psi''(\theta)|\gg|\theta|$.

On this arc
\[
 q(w)=s+\sum_{j=1}^d c_j(-e^{i\theta})^j
             \left(j\frac{w}{w+1}-s\right).
\]
After removing the scalar coefficients and $C^{-m}$, each integral has phase $j\theta-m\psi(\theta)$. Its amplitude, up to a constant of modulus one, is
\[
 W(e^{-i\psi(\theta)})\,\psi'(\theta)
        \left(j\frac{w}{w+1}-s\right).
\]
For the constant term take $j=0$ and reverse the sign. On either interval $a<|\theta|<2a$ near zero the sum of the supremum and total variation of this amplitude is $O(da)$. Indeed the weight has supremum and variation $O(a)$, $\psi'$ is bounded and monotone, and $w/(w+1)=1+e^{-i\theta}/2$. On each remaining interval away from zero this bound is $O(d)$ up to the end of the arc.

For completeness, if a real phase $\varphi$ has $|\varphi''|\ge\lambda>0$ with constant sign, the integral of $A e^{i\varphi}$ over an interval is bounded by a constant times $(\|A\|_\infty+\operatorname{Var} A)/\sqrt\lambda$. The set $|\varphi'|\le\sqrt\lambda$ has length at most $2/\sqrt\lambda$. On each of the other two pieces integrate by parts using the monotonicity of $1/\varphi'$. Applying this argument first on truncated arcs avoids any endpoint singularity in \eqref{eq:phase}.

On a dyadic interval as above, $|(j\theta-m\psi)''|\gg ma$. Its contribution is $O(da/\sqrt{ma})$, uniformly in $j$. Summing over the intervals costs $O(\sqrt d)$ since $\sum_a\sqrt a$ is bounded and $m\asymp d$. The same bound holds on the remaining intervals. Multiplication by $C^{-m}(1+\sum_j|c_j|)$ now proves \eqref{eq:weighted-est}.
\end{proof}

\subsection{Two normalizations on the negative real axis}\label{subsec:real-normalizations}

We prove the lower bounds of Theorem~\ref{thm:poly-sharp}. The expansion
\begin{equation}\label{eq:Gexpand}
 G(u)=g_0+g_2u^2+O(dD|u|^4),\qquad
 |g_0|+|g_2|\ll\sqrt d\,D
\end{equation}
holds on the closed disk. The second bound is Lemma~\ref{lem:oscillatory}. For the remainder, subtract the first two terms and divide by $u^4$ before applying the maximum principle.

\paragraph{The plus problem.}
Here $s=d$, $m=d-1$ and $[w^d]p=\beta$. Since $(p(w)/w^s)'=q(w)/w^{s+1}$, integration with $w=-x$ gives
\begin{equation}\label{eq:plus-ray}
 \beta=\frac{p(-3)}{(-3)^d}
       -\int_3^\infty \rho(x)^mG(u_x)\,\frac{dx}{x^2}.
\end{equation}
By \eqref{eq:Gexpand}, $|G(u_x)|\ll D(\sqrt d+d/x^2)$. Hence \eqref{eq:real-moments} yields
\[
 \tfrac12\le (M+1)3^{-d}
    +O\bigl(D(\sqrt d\,m^{-1/2}+d m^{-3/2})\bigr)\ll D .
\]
This gives $M\gg C^r$, as $M\ge |P(1)|=1$.

\paragraph{The minus problem.}
Now $s=r=d-1$, $m=d$ and $g_0=\beta$. The function $f(x)=p(-x)/(-x)^r$ satisfies
\[
 f(x)=-\beta x-\beta+O(x^{-1}),\qquad
 f'(x)=-\rho(x)^d G(u_x).
\]
The implied constant in the expansion of $f$ can depend on the polynomial. Integrating the derivative of $f(x)+\beta x$ and using its limit $-\beta$ gives the exact identity
\begin{equation}\label{eq:minus-ray}
 \frac{p(-3)}{(-3)^r}=-4\beta+
    \int_3^\infty \bigl(\rho(x)^d G(u_x)-\beta\bigr)\,dx .
\end{equation}
In particular the constant term and the loss from $\rho^d$ have the same sign. By \eqref{eq:Gexpand},
\[
 \begin{aligned}
 |\beta|\left(4+\int_3^\infty(1-\rho(x)^d)\,dx\right)
 &\le (M+1)3^{-r}\\
 &\quad+O\!\left(D\int_3^\infty \rho(x)^d
       \left(\frac{\sqrt d}{x^2}+\frac{d}{x^4}\right)dx\right).
 \end{aligned}
\]
By \eqref{eq:real-moments} the left side is $\gg\sqrt d$ and the right side is $O(D)$. This proves $M\gg\sqrt r\,C^r$. The factor $\sqrt r$ comes from the integral of $1-\rho^d$ after the linear term has been removed.

\subsection{Polynomials vanishing at the endpoints}\label{subsec:faber}

Let $F_j$ be the polynomial part at infinity of $(C\Phi)^j$, with $F_0=1$. These are the monic Faber polynomials of $\mathcal K$. By \eqref{eq:laurent-H} they have rational coefficients and parity $j$. We give the short argument for the bound
\begin{equation}\label{eq:faber-bound}
 \|F_j\|_{\mathcal K}\ll C^j .
\end{equation}
This is the classical argument-variation estimate for Faber polynomials, as in \cite[\S 2]{EG}. For $j\ge1$ and $w$ interior to $\mathcal K$,
\[
 \frac{F_j(w)}{C^j}
 =\frac{1}{2\pi i}\int_{\partial\mathcal K}
       \Phi(\zeta)^j\,\frac{d\zeta}{\zeta-w}.
\]
On a large circle this follows from the Laurent expansion. Deform the circle to the outer boundary of the disks of radius $2+\eta$ with the same centers, then let $\eta\downarrow0$. Continuity of $\Phi$ and the positive distance from $w$ to the boundary justify passage to the limit on the two arcs. The integral with $\Phi^{-j}$ is zero by the same deformation. Subtracting the conjugate of this zero integral before division by $2\pi i$ gives
\[
 \frac{F_j(w)}{C^j}
   =\frac1\pi\int_{\partial\mathcal K}
       \Phi(\zeta)^j\,d\arg(\zeta-w).
\]
On each arc the total variation of the argument is at most $4\pi$. Indeed any ray from $w$ meets the supporting circle at most twice, so one may count preimages of the angle on its monotone pieces. This proves \eqref{eq:faber-bound}, including the boundary by continuity.

For an integer $m\ge6$ take $h\in\{2,3\}$ of the same parity as $m$ and $j=(m-h-4)/2$. Form the monic polynomial
\begin{equation}\label{eq:gm}
 Q_m(w)=w^h(w^2-1)(w^2-9)F_j(w)^2 .
\end{equation}
It has degree $m$, parity $m$, and no constant or linear term. By \eqref{eq:faber-bound} and $|(w-1)(w+3)|=8|\sin\theta|$ on $w=-1-2e^{i\theta}$,
\begin{equation}\label{eq:Qm-bounds}
 \|Q_m\|_{\mathcal K}\ll C^m,\qquad
 |Q_m(-1-2e^{i\theta})|\ll C^m|\sin\theta|
 \quad(-\pi\le\theta\le\pi).
\end{equation}
We also have
\begin{equation}\label{eq:Im}
 I_m=\int_3^\infty\frac{Q_m(-x)}{(-x)^m}\,\frac{dx}{x^2}
      \asymp m^{-1/2}.
\end{equation}
The upper bound follows from \eqref{eq:exterior-max}, \eqref{eq:real-moments} and \eqref{eq:Qm-bounds}. For the reverse inequality, the quotient inside the integral is
\[
 (1-x^{-2})(1-9x^{-2})
           \left(\frac{F_j(-x)}{(-x)^j}\right)^2\ge0 .
\]
The last ratio is the Taylor polynomial of $H(v)^j$ at zero of order $\lfloor j/2\rfloor$, evaluated at $v=x^{-2}$. On $|v|=\delta/(j+1)$ for a sufficiently small fixed $\delta>0$, $|H(v)^j|$ is bounded independently of $j$ by \eqref{eq:laurent-H}. Cauchy's estimate bounds the sum of absolute values of the nonconstant terms by a constant times $\sum_{\ell\ge1}((j+1)/(\delta x^2))^\ell$. For $x\ge A\sqrt{j+1}$ with a sufficiently large absolute $A$, this is at most $1/2$, and both real factors are bounded below. Integrating over that ray proves \eqref{eq:Im}.

The zeros at $\pm1,\pm3$ permit a gain of a full power of $s$ when inverting the differential operator. More precisely, suppose $wp_0'-sp_0=q$, $p_0(-3)=0$, $s$ is a positive integer, and $|q(-1-2e^{i\theta})|\le B|\sin\theta|$ on the whole circle. Then
\begin{equation}\label{eq:inverse-bound}
 \|p_0\|_{D_-}\le \frac{3B}{s}.
\end{equation}
Indeed, travel on either semicircle from $-3$ towards $1$. The radius $R=|-1-2e^{i\theta}|$ decreases from $3$ to $1$ and $2|\sin\theta|\,|d\theta|=-R\,dR$, since $R^2=5+4\cos\theta$. Integrating $(p_0(w)/w^s)'$ on this path gives
\[
 |p_0(w)|\le B|w|^s\int_{|w|}^3 R^{-s}\,dR
 \le 3B|w|^s\int_{|w|}^3 R^{-s-1}\,dR\le 3B/s .
\]
The maximum principle gives \eqref{eq:inverse-bound}.

\subsection{Construction for both signs}\label{subsec:constructions}

For large $r$ take $(s,m)$ from \eqref{eq:sm}. In both cases $q$ below has parity opposite to $s$. We set
\[
 p_0(w)=b w^s+\sum_{\substack{0\le j\le d\\ j\ne s}}
                  \frac{[w^j]q}{j-s}w^j ,
 \qquad wp_0'-sp_0=q .
\]
Choose the free scalar $\lambda$ in $q$ by imposing $p_0(-3)=0$.

\paragraph{The plus problem.}
Take $b=\beta$ and $q=\lambda Q_{d-1}$. Equation \eqref{eq:plus-ray} gives $\lambda=-\beta/I_{d-1}$, so $|\lambda|\ll\sqrt d$. By \eqref{eq:Qm-bounds} and \eqref{eq:inverse-bound}, $\|p_0\|_{D_-}\ll C^d/\sqrt d$.

\paragraph{The minus problem.}
Take $b=-\beta$ and $q=\beta Q_d+\lambda Q_{d-2}$. Now the two highest terms of $p_0$ are $\beta(w^d-w^r)$, and \eqref{eq:minus-ray} gives
\[
 0=-4\beta+\beta\int_3^\infty
         \left(\frac{Q_d(-x)}{(-x)^d}-1\right)dx
         +\lambda I_{d-2}.
\]
As a function of $u$, $Q_d/(C\Phi)^d$ is even, has value $1$ at $0$, and is bounded by an absolute constant by \eqref{eq:Qm-bounds}. Hence it is $1+O(|u|^2)$ throughout the disk. The integrand is therefore $\rho^d-1+O(\rho^d/x^2)$, whose integral is $O(\sqrt d)$ by \eqref{eq:real-moments}. Thus $|\lambda|\ll d$ by \eqref{eq:Im}, and \eqref{eq:inverse-bound} gives $\|p_0\|_{D_-}\ll C^d$.

In both cases the equation for $\lambda$ has rational coefficients and a nonzero slope by \eqref{eq:Im}. With $h\in\{2,3\}$ of parity $m$, put
\[
 p(w)=p_0(w)-p_0(1)w^h,\qquad P(z)=1+p(2z-1).
\]
This changes the bound on $\|p_0\|_{D_-}$ by at most an absolute factor, since $1\in D_-$. It leaves the prescribed parity part and the leading coefficient unchanged. Now $p(0)=p'(0)=p(1)=0$, and $p(-1)=2(-1)^s b=-1$ by parity. Hence all constraints hold, including $A_1=0$. Finally Parseval's identity and Cauchy--Schwarz give
\[
 \|P\|_1\le \sqrt{d+1}
     \left(\frac1{2\pi}\int_{-\pi}^{\pi}|P(e^{i\theta})|^2d\theta\right)^{1/2}
     \le\sqrt{d+1}\,(1+\|p\|_{D_-}).
\]
This proves both upper bounds. For the finitely many remaining $r\ge4$ use $p=\beta(w^d-w^r)$ and enlarge the constants. This completes the proof of Theorem~\ref{thm:poly-sharp}.

\section{A corner forces a change of sign}\label{sec:corner}

For the exact realization at odd ranks we need an additional property of every minimizer of the plus problem. The mechanism is related to the role of nonconvex boundary singularities for asymptotically extremal monic polynomials in \cite[Theorem 2.1 and Corollary 2.1]{SS}. Here the degree of $q$ is only bounded above and its leading coefficient is free. We use the normalization \eqref{eq:plus-ray} to obtain a strict exponential gap.

\begin{proposition}\label{prop:corner}
There are absolute constants $\epsilon>0$ and $d_0$ such that if $d\ge d_0$, $P$ is feasible for $L_r^+$ and $0\le P(z)\le1$ for $0\le z\le1/2$, then
\[
 \|P\|_1\ge (C+\epsilon)^d .
\]
\end{proposition}

\begin{proof}
Use $s=d$, $m=d-1$, $M=\|P\|_1$ and $N=3d(M+1)$. By \eqref{eq:qtrivial} and Theorem~\ref{thm:poly-sharp},
\[
 \|q\|_{\mathcal K}\le N,\qquad N\gg C^m .
\]
Moreover $q$ is nonzero since otherwise $p=\beta w^d$ would contradict $p(1)=0$.

Fix $1<a<C$. The interval hypothesis bounds $p$ by $1$ in modulus on $[-1,0]$. Consequently, for some fixed $0<\eta<1$,
\[
 \sup_{|w+1|\le\eta}|q(w)|\ll d^2 a^d .
\]
Indeed the Chebyshev coefficients of $p((x-1)/2)$ on $[-1,1]$ have modulus at most $2$ by the cosine integral formula. Near $x=-1$ both roots of $v+v^{-1}=2x$ have modulus less than $a$. Choose $\eta$ so that this holds for $x=2w+1$ when $|w+1|\le2\eta$. Then $|T_j(x)|=|(v^j+v^{-j})/2|\le a^j$, and Cauchy's estimate in the smaller disk controls $p'$.

The subharmonic function $V=m^{-1}\log(|q|/N)$ is nonpositive on $\mathcal K$. For all sufficiently large $d$ it is at most $-c_0$ on $|w+1|=\eta$, for an absolute $c_0>0$. Comparison with the radial harmonic function in the annulus yields
\begin{equation}\label{eq:annulus}
 V(w)\le -c_0\frac{\log(2/|w+1|)}{\log(2/\eta)}
       \le -c_1(2-|w+1|)
       \quad(\eta\le |w+1|\le2).
\end{equation}
In the exterior, \eqref{eq:exterior-max} gives $V\le\log|\Phi|$. Near $w_*=i\sqrt3$ this upper bound is $O(|w-w_*|^{3/2})$ by \eqref{eq:exterior-map}, since $h$ has a simple zero there.

Fix a sufficiently small $b>0$. For each $|w-w_*|\le b/10$, at least one quarter of the circle $|\zeta-w|=b$ lies where $\eta<|\zeta+1|\le2-b/3$. To see this take $\zeta=w-b(w_*+1)e^{it}/2$ with $|t|\le\pi/4$ and use
\[
 2-11b/10\le|\zeta+1|
     \le |2-be^{it}|+b/10\le2-b/3 .
\]
On this arc \eqref{eq:annulus} gives $V\le-c_1 b/3$. Elsewhere on the circle $V\le O(b^{3/2})$. The submean inequality now gives $V(w)\le-c_2 b$ throughout $|w-w_*|\le b/10$, since the linear loss dominates the exterior growth.

It follows that $|q|\le N e^{-c_3m}$ on a fixed nondegenerate subarc of $\partial\mathcal K$. Under $u=1/\Phi(w)$ its image is a fixed arc of positive length. On the unit circle $|G|\le N/C^m$, with the additional factor $e^{-c_3m}$ on this arc. Applying the Poisson bound for $\log|G|$ gives
\[
 |G(u)|\le (N/C^m)e^{-c_4m}\qquad (|u|\le1/2).
\]
Indeed one can minorize the indicator of the arc by a nonzero continuous nonnegative function and use the uniform positive lower bound for the Poisson kernel on $|u|\le1/2$.

Choose a fixed $R>3$ so that $|u_x|\le1/2$ when $x\ge R$. On $[3,R]$ one has $\max\rho<1$. Splitting \eqref{eq:plus-ray} at $R$ therefore gives
\[
 \tfrac12\le (M+1)3^{-d}+O\bigl(N C^{-m}e^{-c_5m}\bigr).
\]
Choose $\epsilon>0$ with $C+\epsilon<\min(3,Ce^{c_5})$. If $M<(C+\epsilon)^d$, the right side tends to zero as $d$ grows. This proves the claim.
\end{proof}

\begin{corollary}\label{cor:sign-change}
For every fixed $A>0$ and all sufficiently large $r$ depending on $A$, every polynomial feasible for $L_r^+$ with $\|P\|_1\le AC^r$ has the property that
\[
 \frac12P'(t/2)=\sum_{j=1}^{d}\frac{jc_j}{2^j}\,t^{j-1}
\]
takes both positive and negative values on $0<t<1$. In particular this holds for every minimizer for all sufficiently large $r$.
\end{corollary}

\begin{proof}
Since $P(0)=0$ and $P(1/2)=1$, its derivative is positive somewhere in the open interval. By Proposition~\ref{prop:corner}, the image of the interval leaves $[0,1]$. If $P(z)>1$, apply the mean value theorem on $[z,1/2]$. If $P(z)<0$, apply it on $[0,z]$. In either case the derivative takes a negative value. The last assertion follows from Theorem~\ref{thm:poly-sharp}.
\end{proof}

\section{The upper layers of a low-cost formula}\label{sec:layers}

The real-axis normalization also determines the asymptotic profile of a range of coefficients near degree $r$. Recall from \eqref{eq:witness} that $W_s=2^{s-1}(\binom rs+\binom{r+1}s)$. For $s=r-k\ge1$ write
\begin{equation}\label{eq:deficit}
 Z_{r,k}=\frac{W_s-(-1)^{s-1}c_s}{2^s\binom rs\sqrt r},
 \qquad R_{r,k}=\frac{(-1)^{s-1}c_s}{W_s}.
\end{equation}
Define the functions
\begin{equation}\label{eq:layer-functions}
 \begin{aligned}
 F(t)&=\tfrac12\sqrt{5/\pi}\int_0^1 e^{-5t^2v^2/4}\,dv,\\
 E(t)&=\operatorname{erfc}(\sqrt5\,t/2)=1-2tF(t),\\
 H_1(t)&=tE(t)+(1+5t^2/4)\sqrt{5/\pi}\,e^{-5t^2/4}.
 \end{aligned}
\end{equation}
Here $\operatorname{erfc}(y)=1-(2/\sqrt\pi)\int_0^y e^{-v^2}\,dv$.

\begin{theorem}\label{thm:layers}
Fix $K>0$. Suppose $P$ is feasible for $L_r^+$ and $\|P\|_1\le M$. Put $D=(M+1)C^{-r}$. Uniformly over such polynomials and integers $0\le k\le K\sqrt r$, for all sufficiently large $r$ in terms of $K$, one has, with $t=k/\sqrt r$,
\begin{align}
 Z_{r,k}
 &=F(t)+\frac{1-tF''(t)}{2\sqrt r}
       +O_K\!\left(\frac{1+D}{r}\right),\label{eq:deficit-sharp}\\
 R_{r,k}
 &=E(t)-\frac{H_1(t)}{\sqrt r}
       +O_K\!\left(\frac{1+D}{r}\right).\label{eq:ratio-sharp}
\end{align}
At the endpoint there is the more precise formula
\begin{equation}\label{eq:ratio-endpoint}
 R_{r,0}=1-\sqrt{\frac5{\pi r}}-\frac1r
               +O\!\left(\frac{1+D}{r^{3/2}}\right).
\end{equation}
In particular, if $M=o(rC^r)$, then $Z_{r,k}=F(t)+o(1)$ and $R_{r,k}=E(t)+o(1)$ uniformly on this range.
\end{theorem}

We separate the two estimates needed for the proof. The first concerns the Taylor coefficients in the $w$ variable. The second accounts for the change from $w$ back to $z$.

\begin{lemma}\label{lem:scaled-coefficients}
For any fixed $R>0$ and all sufficiently large $r$ depending on $R$, let $a_{r,\ell}=A_{r-2\ell}/r^{\ell+1/2}$ for $0\le 2\ell\le r$, and put $a_{r,\ell}=0$ for $2\ell>r$. Under the hypotheses of Theorem~\ref{thm:layers}, for every integer $\ell\ge0$,
\begin{equation}\label{eq:scaled-coefficients}
 (2\ell+1)a_{r,\ell}=
    \beta\sqrt{5/\pi}\,\frac{(-5/4)^\ell}{\ell!}
       + O_R\!\left(R^{-\ell}\frac{1+D}{r}\right).
\end{equation}
\end{lemma}

\begin{proof}
In the plus problem $m=r$ and $g_0=-A_r$. Retaining the $g_2$ term of \eqref{eq:Gexpand}, equations \eqref{eq:plus-ray} and \eqref{eq:real-moments} give
\begin{equation}\label{eq:Ar}
 \beta=A_r I_r^*+O(D/r),\qquad
 I_r^*=\int_3^\infty \rho(x)^r\,\frac{dx}{x^2}.
\end{equation}
Indeed the two error integrals are $O(\sqrt r\,D r^{-3/2}+rD r^{-5/2})$, and $(M+1)3^{-d}\ll D/r$ since $C<3$. We claim that
\[
 \sqrt r\,I_r^*=\sqrt{\pi/5}+O(1/r).
\]
For $x\ge3$ we have $\log\rho(x)=-5/(4x^2)+O(x^{-4})$ and $\log\rho(x)\le-c/x^2$, by \eqref{eq:laurent-H} and \eqref{eq:rho-exact}. With $v=\sqrt r/x$, the mean value theorem for the exponential gives
\[
 \left|\rho(\sqrt r/v)^r-e^{-5v^2/4}\right|
      \ll \frac{v^4}{r}e^{-c'v^2}
      \qquad(0<v\le\sqrt r/3).
\]
Integrating and adding the exponentially small Gaussian tail proves the claim. Since $\beta$ is bounded, \eqref{eq:Ar} yields
\begin{equation}\label{eq:Ar-limit}
 \frac{A_r}{\sqrt r}=\beta\sqrt{5/\pi}
                    +O\!\left(\frac{1+D}{r}\right).
\end{equation}

Near infinity write $v=w^{-2}$. Since the term $A_d w^d$ has been removed, the identity for $q$ becomes
\begin{equation}\label{eq:scaled-Laurent}
 \frac{q(w)}{w^r}
 =-\sum_{0\le 2\ell\le r}(2\ell+1)A_{r-2\ell}v^\ell
 =H(v)^rG\!\left(\frac{C}{wH(v)}\right).
\end{equation}
The right side is single-valued in $v$ since $G$ is even. Set $v=z/r$, $|z|\le R$. Uniformly there,
\[
 H(z/r)^r=e^{-5z/4}+O_R(r^{-1}),\qquad
 \left|\frac{C}{wH(v)}\right|\ll_R r^{-1/2}.
\]
The first estimate follows by expanding $\log H$ at $0$. By \eqref{eq:Gexpand}, $(G(C/(wH(v)))-g_0)/\sqrt r=O_R(D/r)$. Thus \eqref{eq:Ar-limit} and \eqref{eq:scaled-Laurent} imply
\[
 \sum_{\ell\ge0}(2\ell+1)a_{r,\ell}z^\ell
   =\beta\sqrt{5/\pi}\,e^{-5z/4}
      +O_R\!\left(\frac{1+D}{r}\right).
\]
Apply Cauchy's coefficient bound to the difference on $|z|=R$.
\end{proof}

For $n\ge0$ put $(b)_n=b(b-1)\cdots(b-n+1)$ with $(b)_0=1$. Set
\[
 T_n(r,k)=
 \begin{cases}
 r^{n/2}(k)_n/(r)_n & (n\le k),\\
 0 &(n>k).
 \end{cases}
\]

\begin{lemma}\label{lem:falling}
Let $t=k/\sqrt r$, $0\le k\le K\sqrt r$, $K_0=\max(1,K)$ and $r\ge4K_0^2$. For all integers $n\ge2$ one has $0\le T_n(r,k)\le t^n$ and
\begin{equation}\label{eq:falling}
 T_n(r,k)=t^n-\binom n2\frac{t^{n-1}}{\sqrt r}
              +O\!\left(\frac{n^4 K_0^n}{r}\right)
\end{equation}
with an absolute implied constant.
\end{lemma}

\begin{proof}
For $n\le k$ the factors of $T_n$ are $t-\delta_j$ for $0\le j<n$, where
\[
 \delta_j=\frac{j}{\sqrt r}\frac{1-k/r}{1-j/r},\qquad
 0\le\delta_j\le j/\sqrt r,\qquad
 \left|\delta_j-\frac{j}{\sqrt r}\right|\le\frac{2jK}{r}.
\]
In particular all factors lie in $[0,t]$. The second derivative of $\prod_{j<n}(t-y\delta_j)$ on $0\le y\le1$ is bounded by $t^{n-2}(\sum_{j<n}\delta_j)^2$. Taylor's formula from $0$ to $1$ gives \eqref{eq:falling}. When $n>k$ the sum of the absolute values of the two displayed main terms is
\[
 t^{n-2}\,\frac{k^2+\binom n2 k}{r}\ll \frac{n^3K_0^n}{r}.
\]
This covers the vanishing terms as well.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:layers}]
In $P(z)=1+p(2z-1)$, the contribution of the highest term to $(-1)^{s-1}c_s$ is $2^{s-1}\binom{r+1}s$ since $A_d=\beta$. All remaining terms of $p$ have degrees congruent to $r$ modulo $2$. Using $\binom{r-2\ell}s/\binom rs=(k)_{2\ell}/(r)_{2\ell}$ when $2\ell\le k$ gives the exact identity
\begin{equation}\label{eq:change-layer}
 Z_{r,k}=\frac1{2\sqrt r}
       +(-1)^r\sum_{\ell\ge0}a_{r,\ell}T_{2\ell}(r,k).
\end{equation}
Take $R>K_0^2$ in Lemma~\ref{lem:scaled-coefficients}. Since $T_{2\ell}\le K_0^{2\ell}$, the sum of its coefficient errors in \eqref{eq:change-layer} is $O_K((1+D)/r)$. The signed main coefficients are exactly those of
\[
 F(t)=\frac12\sqrt{5/\pi}
          \sum_{\ell\ge0}\frac{(-5/4)^\ell t^{2\ell}}{(2\ell+1)\ell!},
\]
since $(-1)^r\beta=1/2$. By Lemma~\ref{lem:falling} the first correction is $-tF''(t)/(2\sqrt r)$. The remaining sum is $O_K(1/r)$, since the series still converges absolutely after multiplication of its coefficients by $(2\ell)^4 K_0^{2\ell}$. This proves \eqref{eq:deficit-sharp}.

Finally, the exact conversion factor in \eqref{eq:deficit} is
\begin{equation}\label{eq:change-ratio}
 R_{r,k}=1-\frac{2\sqrt r(k+1)}{r+k+2}Z_{r,k},\qquad
 \frac{2\sqrt r(k+1)}{r+k+2}
   =2t+\frac{2(1-t^2)}{\sqrt r}+O_K(r^{-1}).
\end{equation}
The coefficient subtracted at order $r^{-1/2}$ is $2(1-t^2)F(t)+t(1-tF''(t))$. Differentiating $2tF(t)=1-E(t)$ twice and using $-E'(t)=\sqrt{5/\pi}\,e^{-5t^2/4}$ reduces this expression to $H_1(t)$ in \eqref{eq:layer-functions}. This proves \eqref{eq:ratio-sharp}. At $k=0$ keep the exact factor $2\sqrt r/(r+2)$ and use $Z_{r,0}=F(0)+1/(2\sqrt r)+O((1+D)/r)$. This yields \eqref{eq:ratio-endpoint}.
\end{proof}

\begin{corollary}\label{cor:positive-deficit}
For each fixed $K>0$ there exist $c_K>0$ and $r_K$ such that every polynomial feasible for $L_r^+$ with $r\ge r_K$ and $\|P\|_1\le c_K rC^r$ satisfies
\[
 W_{r-k}-(-1)^{r-k-1}c_{r-k}>0
 \qquad (0\le k\le K\sqrt r).
\]
Consequently, vanishing of any nontrivial nonnegative linear combination of these deficits forces $\|P\|_1\gg_K r C^r$. The coefficients of the combination may depend on $r$.
\end{corollary}

\begin{proof}
The continuous function $F$ has a strictly positive minimum on $[0,K]$. In \eqref{eq:deficit-sharp} take $M=\|P\|_1$, choose $c_K$ sufficiently small, and then take $r_K$ sufficiently large. This gives a uniform positive lower bound for $Z_{r,k}$.
\end{proof}

The distinction between the two normalizations in \eqref{eq:deficit} matters at the endpoint. For $M=O(C^r)$ the ratio $R_{r,0}$ tends to $1$, while the deficit divided by $2^r\sqrt r$ tends to the strictly positive value $\tfrac12\sqrt{5/\pi}$.

%% file: attainment.tex
\section{Attaining the minimum on a single prime table}\label{sec:attain}

A univariate optimizer prescribes only the totals \(c_s\). We must distribute each total among the queries of its size so that every marked point and the conductor vector have zero residual. To preserve the coefficient norm we may use only the sign of \(c_s\) within layer \(s\).

\subsection{Two explicit choices of marks}
Use Proposition~\ref{prop:crt} with either of the following sets of nonempty short representatives.
\begin{equation}\label{eq:marks}
 \begin{aligned}
 \mathcal M_+ &=\{S\in\mathcal X: |S|=1
                  \ \text{or}\ (|S|\ge1,\ |S|\equiv d\pmod2)\},\\
 \mathcal M_- &=\{S\in\mathcal X: |S|=1
                  \ \text{or}\ (|S|\ge1,\ |S|\equiv r\pmod2)\}.
 \end{aligned}
\end{equation}
For \(r\ge4\) these yield windows of plus and minus type, respectively. Indeed the conductor is absorbed by the singletons. All unmarked nonempty points have one parity, on which the constant term in \(a\) is forced. The remaining values are corrected by point generators, including the origin. This proves admissibility by \eqref{eq:depth}. In the plus construction the unmarked layers \(r-2\) and \(r\) must agree. As \(\binom rs>\binom{r-2}s\) for \(1\le s\le r\), \eqref{eq:witness} excludes every one of \(D_1,\ldots,D_r\) from this space.

\begin{proposition}\label{prop:marked}
For \(r\ge4\) and either choice in \eqref{eq:marks}, the exact cost of its window is the corresponding minimum \(L_r^\pm\) with the extra constraint \(A_1=0\). In particular these two costs are respectively of orders \(C^r\) and \(\sqrt r\,C^r\). In the plus case with even \(r\), and the minus case with odd \(r\), the extra constraint is automatic.
\end{proposition}
\begin{proof}
Necessity follows from Theorem~\ref{thm:reduction} and the singleton marks. For sufficiency distribute each \(c_s\) equally among all \(s\)-sets. By symmetry each level \(j\) of the folded residual has the common value \(B'_j/\binom nj\), with \(B'_j\) as in \eqref{eq:fold}. This vanishes on every mark by \eqref{eq:two-problems} and \(A_1=0\). The constant and origin tests hold, and the cost is \(\|P\|_1\). The orders now follow from Theorem~\ref{thm:poly-sharp}.
\end{proof}

In the plus case it is enough to use subsets of one fixed \(d\)-set \(H\), distributing \(c_s\) uniformly within \(H\). For \(j<r\) a point inside \(H\) has residual \(A_j/\binom dj\), and a point outside it has zero residual. The only new contribution from folding lands at \(H^c\), of size \(r\), where there is no mark. Thus at most \(2^d-1\) readings suffice for this construction.

Neither type has a uniform upper bound of the indicated order. Fix \(r\ge4\). Leave just two distinct points of level \(j\) unmarked, with \(j=r\) or \(r-1\), and mark every other nonempty point. Proposition~\ref{prop:crt} gives an actual window whose only table constraint is equality at the two points. It has \(\Gamma=\{(-1)^j\}\) and contains both \(a\) and \(f_*\). Thus in \emph{each} type there is a proper subspace with cost exactly \(2\cdot3^r-1\).

\subsection{An allocation lemma for odd moments}
At odd ranks \(r=2h+1\) the plus problem need not force \(A_1=0\). To remove the singleton constraint while retaining \(u\), we shall mark just the nonempty even layers. For an arbitrary feasible plus vector \(c\), put
\begin{equation}\label{eq:Pascal}
 y_s=\frac{s c_s}{2^s},\qquad
 W_{js}=\binom{s-1}{2j-1}
       \quad (1\le j\le h,\ 1\le s\le d).
\end{equation}
Here \(y_s\) is an auxiliary vector, distinct from the functionals \(y_J\), and the matrix \(W\) has two indices. Then \(Wy=0\), since \((Wy)_j=2jA_{2j}\). Call \(x\in\ker W\) a \emph{conformal part} of \(y\) if \(x_s\) lies between \(0\) and \(y_s\) for every \(s\), allowing either order of the endpoints.

\begin{lemma}\label{lem:allocation}
If \(\sum_s y_s t^{s-1}\) takes both signs on \(0<t<1\), there are conformal parts \(x^-,x^+\) with
\[
                    \sum_s x^-_s<0<\sum_s x^+_s .
\]
\end{lemma}
\begin{proof}
We recall the conformal decomposition of a vector in a subspace \cite{Rockafellar}. In the closed orthant determined by the current vector, restrict to its support and choose a nonzero kernel vector of smallest support. Its kernel on that support is one-dimensional, since otherwise one could move in an independent direction until a coordinate first vanishes. Hence it has inclusion-minimal support among all nonzero kernel vectors. Scale it up until subtracting it first kills a coordinate of the current vector, and iterate on the remainder. This expresses \(y\) as a sum of conformal parts of minimal support.

For one such part \(x\) let its support be \(s_0<\dots<s_k\), and put \(n_i=s_i-1\). We claim that
\begin{equation}\label{eq:circuit-sign}
                    \sum_{i=0}^k x_{s_i} t^{n_i}\ne0\quad(0<t\le1).
\end{equation}
This is clear for \(k=0\). For \(k>0\), recall that the Pascal minor with increasing row indices \(a_i\) and increasing column indices \(b_i\) is nonnegative, and positive precisely when \(a_i\le b_i\) for all \(i\) \cite{GV}. Indeed \(\binom ba\) counts paths from \((0,-a)\) to \((b,0)\) with steps \((1,0),(1,1)\). Exchanging tails at the first intersection cancels the intersecting families in the determinant. Disjoint paths preserve order. When all inequalities hold, taking each path's upward steps last gives such a family.

After deletion of any one support column, the remaining columns have rank \(k\). A nonzero minor using any \(k\) odd rows stays positive on replacing their indices by the smallest possible ones, \(1,3,\ldots,2k-1\). Above these \(k\) rows append the row \((t^{n_i})_{0\le i\le k}\). The new determinant is positive on \(0<t\le1\). To see this use the factorization
\[
 \binom na=\sum_{\ell=a}^{n}\binom{\ell}a(1-t)^{\ell-a}
                                  \binom n\ell t^{n-\ell}.
\]
The added row uses only the intermediate index \(0\), with coefficient one. In the Cauchy--Binet expansion for \(0<t<1\), both factors of every term are nonnegative by positive row and column scaling of Pascal minors and expansion along the added row. The term with intermediate indices \(0,1,3,\ldots,2k-1\) is positive. Its first factor is one, and its second is positive by the matching inequalities for \(n_1,\ldots,n_k\) after deletion of \(n_0\). At \(t=1\) the same Pascal minor suffices. The cofactor vector in the top row is a nonzero multiple of \(x\) on this support. This proves \eqref{eq:circuit-sign}.

Each summand in the conformal decomposition therefore gives a polynomial of constant strict sign on \((0,1]\). Since their sum changes sign, some have opposite signs at \(1\). These give the desired two parts.
\end{proof}

\subsection{Canceling the conductor without increasing the norm}
For odd \(r\ge5\) use the marks
\[
 \mathcal M_{\mathrm{even}}=\{S\in\mathcal X: |S|>0,\quad 2\mid |S|\}.
\]
This leaves exactly one additional generator \(u\) beyond the constant, the origin and the marked atoms. The window has plus type because its unmarked odd layers above 1 force \(\gamma=-1\), and this representation is possible with no \(u\)-term. Fix a basis label \(i\ne v\). For a conformal part \(x\) of \(y\), put
\begin{equation}\label{eq:split}
 t_s=2^s x_s/d,\qquad
 b_J(x)=
 \begin{cases}
 t_s/\binom{n-1}{s-1},& i\in J,\\
 (c_s-t_s)/\binom{n-1}s,& i\notin J
 \end{cases}
 \quad (|J|=s).
\end{equation}
Both groups exist, and \(t_s\) lies between \(0\) and \((s/d)c_s\). Thus every layer retains its sign and total. For each marked layer \(2j\), the residuals at points containing \(i\) sum to
\[
 \sum_s t_s2^{-s}\binom{s-1}{2j-1}=(Wx)_j/d=0 .
\]
There is no top fold on these layers, since \(r\) is odd. The total is \(A_{2j}=0\). Permutations fixing \(i\) act transitively within each group of points, so the residual vanishes at each marked point. This symmetry is imposed on \eqref{eq:split}, with no symmetry assumption on the conductor.

The residual is \(z(x)=d^{-1}\sum_s x_s\) at \(\{i\}\) and \((A_1-z(x))/(n-1)\) at every other singleton. Thus the conductor residual is
\begin{equation}\label{eq:conductor}
 E(x)=z(x)\log p_i+\frac{A_1-z(x)}{n-1}
                          \sum_{j\in[2r]\setminus\{i\}}\log p_j .
\end{equation}
There is no logarithm attached to \(v\). For a plus minimizer at sufficiently large odd rank, Corollary~\ref{cor:sign-change} applies to \(\sum_s y_s t^{s-1}=P'(t/2)/2\). Lemma~\ref{lem:allocation} gives \(z(x^-)<0<z(x^+)\). Keep all primes except \(p_i\) fixed and take \(p_i\) large in its prescribed residue class. The resulting \emph{single} table has \(E(x^-)<0<E(x^+)\). The convex combination of the two coefficient vectors with weight
\[
                 \frac{E(x^+)}{E(x^+)-E(x^-)}
\]
on \(b(x^-)\) is exact on \(u\) and on every other generator. Since all coefficients in layer \(s\) have the weak sign of \(c_s\), the net cost is exactly \(\sum_s|c_s|\).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
By Theorems~\ref{thm:reduction} and~\ref{thm:poly-sharp}, for all sufficiently large \(r\) the lower bounds for every admissible window outside the plus type strictly exceed \(L_r^+\). Every plus window costs at least \(L_r^+\). Proposition~\ref{prop:marked} attains this bound for even \(r\), and \eqref{eq:split}--\eqref{eq:conductor} attain it for sufficiently large odd \(r\). Theorem~\ref{thm:poly-sharp} gives the asserted growth and limit.

Each set of marks used here has size \(\asymp4^r\). Indeed \(\sum_{j=0}^r\binom nj=4^r\), and the alternating sum equals \((-1)^r\binom{2r}r=O(4^r/\sqrt r)\). The columns in Proposition~\ref{prop:crt} are distinct by the singleton marks or, for \(\mathcal M_{\mathrm{even}}\), by the pairs of basis labels. This gives the claimed \(T\).

To bound the large prime at odd rank, minimize the plus norm by splitting each variable into positive and negative parts. A basic optimum exists, since the optimal face is nonempty and bounded. The system has \(O(d)\) rows and columns, with integral entries of size \(\exp(O(d))\) after multiplying by \(2^d\). Cramer's rule gives numerators and a common denominator at most \(\exp(O(d^2))\). Maximize and minimize \(\sum_s x_s\) in the box of conformal parts with \(Wx=0\). The same bound holds for these vertices, since the common denominator of \(y\) need only clear the right-hand column in a determinant. Thus \(|z(x^\pm)|\ge\exp(-O(d^2))\). With the initial bounds of Proposition~\ref{prop:crt} on the other primes, \eqref{eq:conductor} has the two required signs once \(\log p_i\) exceeds a threshold of size at most \(\exp(O(r^2))\). Imposing \(p_i\equiv1\bmod 2^a\) with a sufficiently large \(a\le\exp(O(r^2))\) and using the least-prime estimate at the end of Section~\ref{sec:span} gives the bound on \(\log p_i\). The convex weight itself may involve logarithms.
\end{proof}

\begin{corollary}\label{cor:equality}
For sufficiently large \(r\), an admissible window attains \(B_r\) if and only if it is of plus type and some plus minimizer has an allocation with the following properties. The coefficients in each layer sum to \(c_s\) and have its weak sign, with all zero if \(c_s=0\). The folded residual vanishes at the marks, has opposite values on the ends of each edge, and is orthogonal to \(u\).
\end{corollary}
\begin{proof}
Necessity follows from equality in \(\sum_J|b_J|\ge\sum_s|c_s|\ge L_r^+\) for a minimizing formula. Conversely the tests listed, together with \(P(1)=P(1/2)=1\), give exactness on all generators of \eqref{eq:point-edge}.
\end{proof}

\subsection{The cost of retaining the next layer}
\begin{proof}[Proof of Theorem~\ref{thm:price}]
Let \(\mathcal R=R_{p,T}\) be an admissible window space. More generally, suppose that it contains a combination
\[
     \sum_{0\le k\le K\sqrt r}\lambda_k D_{r-k},
     \qquad \lambda_k\ge0,\quad\sum_k\lambda_k>0 ,
\]
with \(K>0\) fixed and \(r\) sufficiently large. Testing on that combination makes the same combination of \(W_s-(-1)^{s-1}c_s\) vanish by \eqref{eq:single}. On a plus window Corollary~\ref{cor:positive-deficit} forces \(M\gg_K rC^r\). On a minus window \(M\gg\sqrt r\,C^r\) by Theorem~\ref{thm:poly-sharp}. In all other cases \eqref{eq:lowerother} is stronger still. For the reverse bound with \(D_r\) alone, use \(\mathcal M_-\). It marks all of layer \(r\), so it contains \(D_r=W_r a-(-1)^r2^r\sum_{|S|=r}e_S\) in its table space. Proposition~\ref{prop:marked} gives the matching cost.

Finally, any sequence of admissible windows with exact depth-\(d\) formulas of cost \(M=O(C^r)\) must eventually have plus type. Apply Theorem~\ref{thm:layers} using \(\|P\|_1\le M\) to obtain \eqref{eq:front-law}. In particular \(B_r^{[1]}/B_r\asymp\sqrt r\).
\end{proof}

%% file: examples.tex
\section{Examples and scope}\label{sec:examples}

\subsection{A strict endpoint}
Take \(r=1\), \(p=(17,41)\). The conductors are \(1,17,41,697\). For \(0<T\le\log3\), the space in \eqref{eq:point-edge} is spanned by \(\mathbf1,e_\varnothing,u\), of dimension three. The prime \(3\) is a nonsquare at both \(17\) and \(41\), so for \(T>\log3\) it adds \(e_{\{v\}}\). The dimension becomes four since \(\log17\ne\log41\). At every positive \(T\), the two radial tables \(a,f_*\) already belong to the span of \(\mathbf1,e_\varnothing\). Thus the depth is two and the cost is five on both sides of the jump.

\subsection{Three distinct windows at rank five}
For \(r\ge4\), choosing all odd layers gives \(\mathcal M_+\) exactly when \(r\) is even. At \(r=5\) it gives \(\mathcal M_-\). To see the difference between this choice, \(\mathcal M_+\) and \(\mathcal M_{\mathrm{even}}\), use Proposition~\ref{prop:crt} three times. In the third case fix \(i\in[10]\) and take \(\log p_i>(11/50)\sum_{j\in[10]\setminus\{i\}}\log p_j\). All three windows have minimum depth six. Their coefficients and exact costs are as follows. Each row lists the sizes of the marked layers, the query totals, and the norm.
\[
\begin{array}{c@{\qquad}r@{\qquad}r}
\toprule
 \{|S|:S\in\mathcal M\} & (c_1,c_2,c_3,c_4,c_5,c_6)& \kappa_6\\
\midrule
 1,3,5 & (-4,25,0,-100,112,-32)&273\\
 1,2,4 & (3,6,-24,0,48,-32)&113\\
 2,4   & (5,0,-20,0,48,-32)&105\\
\bottomrule
\end{array}
\]
For the upper bounds, use \(A_j=\sum_{s=\max(1,j)}^d2^{-s}\binom sj c_s-\mathbf1_{j=0}\). All three rows give \(P(1)=P(1/2)=1\) and \(A_6=-1/2\). The vectors \((B'_0,\ldots,B'_5)\) from \eqref{eq:fold} are
\[
 (0,0,-15/4,0,15/4,0),\quad (0,0,0,2,0,-2),\quad
 (0,-1/2,0,5/2,0,-2).
\]
For the first two rows distribute uniformly over all sets of each size. In the last row take the two vectors of totals on sets containing \(i\) in \eqref{eq:split} to be
\[
 (5/6,0,0,0,0,0),\qquad (0,0,-10,0,40,-32).
\]
Both satisfy \(\sum_s t_s2^{-s}\binom{s-1}{j-1}=0\) for \(j=2,4\). The singleton residuals, listed at \(i\) and at any other label, are \((5/12,-11/120)\) and \((-1/2,0)\). The imposed inequality makes the two conductor residuals strictly opposite in sign. A convex combination preserves every layer norm and cancels the conductor.

For the lower bounds take the following radial tables \(f=(f_0,\ldots,f_5)\), in the same order. On the right are their actual readings at sizes \(1,\ldots,6\).
\[
\begin{array}{r@{\qquad}r}
\toprule
 (f_0,f_1,f_2,f_3,f_4,f_5) & (\bar y_1,\bar y_2,\bar y_3,\bar y_4,\bar y_5,\bar y_6)\\
\midrule
 (273,-275,281,-289,281,-191)&(-1,1,1/4,-1,1,-1)\\
 (113,-111,113,-127,741/5,-127)&(1,1,-1,-4/5,1,-1)\\
 (105,-103,299/3,-103,347/3,-103)&(1,-1/3,-1,-1/3,1,-1)\\
\bottomrule
\end{array}
\]
Each row is constant on the unmarked nonempty points. Hence it belongs to the required space, even without using the conductor. Set \(f_6=f_5\) and compute \(\bar y_s=2^{-s}\sum_{j=0}^s\binom sj f_j\). The table gives \(|\bar y_s|\le1\), so \eqref{eq:dual} proves all three lower bounds.

In particular \(D_5=(112,-112,112,-112,112,-80)\) belongs to the first space. Its only nonzero reading is \(1\) at size five. Applying the second row's formula there would give \(48\) instead of \(112\). In the second and third spaces, levels three and five must have the same value, so this test table is absent. The three calculations determine the costs of the specified windows and leave the global value at rank five undecided.

\subsection{Questions left by the reduction}
Theorem~\ref{thm:main} reduces the leading-constant question to one sequence of rational extremal problems. The estimates here do not determine whether \(B_r/C^r\) converges, or the first rank from which \eqref{eq:main} holds. It would also be useful to determine how small the conductors can be made while attaining the exact minimum at odd ranks. The proof bounds the size needed to force opposite errors on a distinguished coordinate. A different allocation might require substantially smaller primes.